\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,xcolor,enumitem}
\usepackage[hmargin=30mm,vmargin=28mm,headheight=14pt]{geometry}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\OO}{\mathcal O}
\newcommand{\bQ}{\overline{\Q}}
\newcommand{\bF}{\overline{\F}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rb}{\overline r}
\newcommand{\Nm}{\mathrm N}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\disc}{\mathfrak d}
\newcommand{\cond}{\mathfrak n}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\qq}{\mathfrak q}
\newcommand{\mm}{\mathfrak m}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\St}{\mathrm{St}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\la}{\mathfrak l}

\newcommand{\n}{\mathfrak n}

\newcommand{\nep}{\nu_q}
\newcommand{\us}{\mathbf{1}}
\newcommand{\nrd}{\operatorname{nrd}}
\newcommand{\trd}{\operatorname{trd}}
\newcommand{\Nn}{\mathrm N\mathfrak n}
\newcommand{\Na}{\mathrm N\mathfrak a}
\newcommand{\frb}{\mathfrak b}
\newcommand{\Kq}{K(\qq)}
\newcommand{\Arch}{G_\infty}
\allowdisplaybreaks[1]
\newcommand{\Ad}{\operatorname{Ad}^{0}}
\newcommand{\ram}{\mathcal U}
\newcommand{\cF}{\mathcal F}
\newcommand{\Res}{\operatorname{Res}}
\usepackage{array}
\hypersetup{pdftitle={Serre modularity over totally real fields by a Rankin--Selberg average}}
\title[Serre modularity over totally real fields]{Serre modularity over totally real fields\\ by a Rankin--Selberg average}
\author{L.~Demb\'el\'e, L.~Dieulefait, N.~Freitas and A.~Pacetti}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We give an argument for weak Serre modularity over totally
real fields. In the case of nonsoluble image we take a
single lift of parallel weight two in the given residual
characteristic, with a prescribed supercuspidal place, and
prove its modularity by Weil's converse theorem. The
analytic properties of its twists by Hecke characters are
deduced from those of its Rankin--Selberg products with
Hilbert forms of varying principal congruence level.
A definite quaternion trace and a mean estimate on
quadratic norms evaluate a weighted average of these
products at the scale of the functional equation. Its
constant term expresses the Hecke eigenvalues of the given
system as a fixed linear combination of those of finitely
many Hilbert forms. The products themselves are controlled
by joint prime estimates for abelian varieties with real
multiplication.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

We consider the weak form of Serre's conjecture, with
no prescribed level or weight.

\begin{thm}\label{serre}
Let $K$ be a totally real field with absolute Galois
group $G_K$ and let $p$ be any prime. Every continuous
absolutely irreducible representation
\[
             \rb:G_K\longrightarrow\GL_2(\bF_p)
\]
with determinant $-1$ on every real conjugation occurs
on reduction of a regular algebraic cuspidal Hilbert
eigenform over $K$.
\end{thm}

At two the condition on real conjugations is vacuous.
The proof separates a characteristic-zero modularity
criterion, Theorem~\ref{detector}, from the construction
of one lift to which it applies. Both arguments work
in the original coefficient characteristic.

The criterion is proved in the classical manner. After a
soluble base change we show that the $L$-function of the
lift, twisted by an arbitrary Hecke character, is entire,
bounded in vertical strips and satisfies the expected
functional equation. Then we apply
the converse theorem of Weil \cite{We1,We2}, in the form
given by Jacquet and Langlands \cite{JL}. The new point is
the source of these analytic properties. We do not study
the twists directly. We deduce them from the holomorphy of
the Rankin--Selberg products of the lift with Hilbert forms
of weight two (Theorem~\ref{twists}). For such products
holomorphy follows from the joint prime estimates of
Goel \cite{Go}.

\medskip\noindent\textbf{Comment on the approach.}
This paper changes the presentation of our other proof of
Theorem~\ref{serre}, given in \cite{DDFP}. The analytic input and the construction
of the lift are the same, but the argument is reorganized so
that the modularity criterion rests on a converse theorem:
holomorphy of Rankin--Selberg products is first converted
into the analytic properties of all twists by Hecke
characters, and modularity then follows from the theorem of
Weil and Jacquet--Langlands. Our aim is to bring out this
route. It follows the idea of our two papers of
23~December 2026, where a converse theorem was applied first
to Serre's conjecture over $\Q$ \cite{DDFP1} and then to the
modularity of abelian varieties of $\GL_2$-type over
imaginary quadratic fields \cite{DDFP2}.

\subsection{Outline}\label{outline}

The paper has two parts, which can be read independently.

\smallskip
\noindent\textbf{Part A: one lift}
(Section~\ref{res} and Appendix~\ref{appfive}).
For soluble image the theorem follows from automorphic
induction and the theorem of Langlands and Tunnell. For
nonsoluble image we construct a lift $r$ of $\rb$ of
parallel weight two with three properties: its determinant
is the cyclotomic character times a character of finite
order, it is modular over some totally real Galois
extension of $K$, and its Weil parameter at one auxiliary
place $\la$ is an irreducible tame induction.
Outside the exceptional case in characteristic five we use
the prescribed lift theorem of Emerton, Gee, Pan and Zhu
\cite{egpz}. For odd $p$ we obtain potential modularity
from Snowden and Khare--Thorne \cite{sno,KT}. At two
we construct local lifts with cyclotomic determinant and
use a congruence on a definite quaternion algebra to match
the ordinary places of the global lift. This allows us to
pass from Thorne's ordinary form \cite{Th2} to Kisin's
lifting theorem \cite{Kis}. Appendix~\ref{appfive} treats
the exceptional image by imposing a fixed Steinberg
condition at a prime of unipotent residual Frobenius.

\smallskip
\noindent\textbf{Part B: the criterion}
(Sections~\ref{reduction}--\ref{end}).
Theorem~\ref{detector} asserts that such a lift is modular
over $K$. A soluble base change $F/K$ brings us to the
following situation. We are given the family
$\pi=(\pi_v)$ of unitary local parameters of $r|_{G_F}$.
It has trivial central character and weight two at the
real places. It is unramified and tempered outside a finite
set $R$ of places, where it is Steinberg or depth-zero
supercuspidal. We must show that $\pi$ is a cuspidal
automorphic representation. Potential modularity gives the
meromorphic continuation and the functional equation of
every $L$-function of $\pi$ used below, by Brauer induction,
but no control of its poles in the critical strip.
The proof has three steps.

\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=*,itemsep=3pt,topsep=4pt]
\item \emph{Products.}
For a prime $\qq\notin R$ of norm $q$ let $\cF_\qq$ be the
set of cuspidal Hilbert forms $\tau$ of weight two with the
components of $\pi$ at $R$ and principal congruence level
at $\qq$. If $\tau$ is ramified at $\qq$, then $\pi$
differs from $\tau$ and the completed product
$\Lambda(s,\pi\times\tau)$ is entire
(Proposition~\ref{goel}). The proof uses simultaneous
potential automorphy \cite{blggt} and the joint prime
estimates of Goel \cite[Proposition~2.1 and Corollary~2.3]{Go}
on two real multiplication planes. The estimates are used
for one pair at a time. No uniformity in the varying form
is required.
\item \emph{From products to twists.}
Theorem~\ref{twists} converts this information into a
linear relation between normalized Hecke eigenvalues,
\begin{equation}\label{introrel}
   \lambda_\pi(\mm)=\sum_{\tau\in\cF^0}c_\tau\,\lambda_\tau(\mm),
\end{equation}
valid for all ideals $\mm$ prime to $R$. Here $\cF^0$ is the
finite set of forms as above which are unramified outside
$R$, and the $c_\tau$ are constants. Consequently, for
every Hecke character $\omega$ of $F$,
\[
  \Lambda(s,\pi\otimes\omega)
     =\sum_{\tau\in\cF^0}c_\tau\,\Lambda(s,\tau\otimes\omega).
\]
By Hecke's theory for the cusp forms $\tau$ the right side
is entire, bounded in vertical strips, and has the
functional equation of $\pi\otimes\omega$. This includes the
characters $\omega$ which are not algebraic.
\item \emph{The converse theorem.}
By Theorem~\ref{converse}, $\pi$ is a cuspidal automorphic
representation. Soluble descent returns to $K$.
\end{enumerate}

\noindent The argument is direct. At no point do we
suppose that $r$ is not modular. The relation
\eqref{introrel} is of course stronger than the analytic
properties of the twists, and it can also be exploited
without the converse theorem; see Remark~\ref{shortcut}.
A reader interested only in the new point may read
Sections~\ref{reduction} and~\ref{end}, taking for granted
Lemmas~\ref{mixed} and~\ref{edge}, Corollary~\ref{hecke}
and Proposition~\ref{error}.

\subsection{The mechanism of Step 2}\label{mechanism}

Fix $\mm$ and a prime $\qq$ of large norm $q$. Each
$\tau\in\cF_\qq$ receives a weight $\nep(\tau)>0$,
proportional to the dimension of its invariants at $\qq$,
of total mass one. We consider the weighted average of the
products through its inverse Mellin transform
\[
 \Theta(y)=\sum_{\tau\in\cF_\qq}\nep(\tau)\,\lambda_\tau(\mm)\,
   \frac1{2\pi i}\int_{\Rea s=2}
     \Arch(s)\,U_\tau(q^{-s})\,L(s,\pi\times\tau)\,y^{-s}\,ds ,
\]
and we evaluate it in two ways for $y$ of size $q^{-2}$.
Here $\Arch$ is the archimedean factor and $U_\tau$ is a
polynomial of degree at most four described below.

\smallskip
\noindent\emph{The functional equation.}
The product $\Lambda(s,\pi\times\tau)$ has conductor
$Hq^4$, $Hq^2$ or $H$ according to the type of $\tau$ at
$\qq$, with $H$ fixed, and root number one. The reciprocal
polynomial $U_\tau$ makes all of them satisfy the
functional equation of conductor $Hq^4$. Thus $\Theta(y)$
is related to $\Theta(1/(Hq^4y))$, and the scale of the
equation is $y\asymp q^{-2}$. For the members ramified at
$\qq$ the products are entire by Step~1 and the relation is
exact. The members unramified at $\qq$ are the elements of
$\cF^0$. Nothing is assumed about their products in the
open critical strip. On $\Rea s\ge1$ the function
$L(s,\pi\times\tau)$ has at most a simple pole at $s=1$,
of residue $\varrho_\tau$. Its polar
term has size $y^{-1}\asymp q^2$, whereas
$\nep(\tau)\asymp q^{-2}$. The two powers of $q$ cancel.
With $h=\sqrt H$ and an explicit constant $\varkappa>0$ we
find, for each fixed $u>0$,
\begin{equation}\label{introfe}
 \Theta\Big(\frac{u}{hq^2}\Big)-\frac1u\,\Theta\Big(\frac1{uhq^2}\Big)
   =\varkappa\Big(\frac1u-1\Big)
       \sum_{\tau\in\cF^0}\varrho_\tau\,\lambda_\tau(\mm)+o(1)
\end{equation}
as $q\to\infty$ (Lemma~\ref{fe}).

\smallskip
\noindent\emph{The trace.}
Expanding the Dirichlet series, $\Theta$ involves the
averages $\sum_\tau\nep(\tau)\lambda_\tau(\mm)\lambda_\tau(\n)$.
By the Jacquet--Langlands correspondence these are traces
of Hecke operators on a definite quaternion algebra
(Section~\ref{definite}). The identity contributes an
explicit term $b_\mm(\n)$, supported on the ideals $\n$
for which $\mm\n$ is a square. A nonscalar element which is
scalar modulo $\qq$ has reduced norm $\gg q^2$, so the
other terms occur only for $\Nn\gg q^2$. This is the very
scale of the functional equation, and they cannot be
avoided by shortening the sum. We control them by
estimating the absolute Hecke coefficients of the fixed
system on the values of quadratic polynomials
(Section~\ref{means}). On the primes where the polynomial
has roots, three second moments give the strict saving.
They correspond to the trivial character, the original
plane and its trace-zero adjoint. Brumley's lower bound
\cite{Br} controls the denominators in Brauer induction
uniformly in the quadratic field. There is one more
contribution at this precision. The quadratic term of
$U_\tau$ selects the unramified twists of Steinberg at
$\qq$ and restores the Euler factor at $\qq$ lost by
coprimality.

\smallskip
\noindent\emph{The constant term.}
What remains is a smooth sum of $b_\mm(\n)\lambda_\pi(\n)$.
Up to Euler factors at $R$ and at the primes dividing
$\mm$, its Mellin transform is
\[
   \Arch(s)\,\zeta_F(2s)\,
       \frac{L(2s+1,\Ad\pi)}{\zeta_F(4s+2)} ,
\]
with simple poles at $s=1/2$ and $s=0$ and no others on
$\Rea s\ge0$. The pole at zero comes from the archimedean
factor. The Euler factors at the primes dividing $\mm$
take the value $\lambda_\pi(\mm)$ there
(Lemma~\ref{local}). Hence
\begin{equation}\label{introasym}
 \Theta\Big(\frac{u}{hq^2}\Big)
    =a_\mm\,q\,u^{-1/2}+C_0\,\lambda_\pi(\mm)+o(1),
       \qquad C_0\ne0
\end{equation}
(Proposition~\ref{constant}). Thus the trace evaluates the
weight $\tau\mapsto\lambda_\tau(\mm)$ at the point $\pi$,
although $\pi$ is not known to belong to the family.

\smallskip
\noindent\emph{Comparison.}
Insert \eqref{introasym} at $u$ and at $1/u$ into
\eqref{introfe}. The terms of order $q$ cancel, since
$u^{-1/2}$ satisfies the functional equation. The constant
term does not, and we obtain
\[
  C_0\,\lambda_\pi(\mm)=-\varkappa\sum_{\tau\in\cF^0}
                 \varrho_\tau\,\lambda_\tau(\mm).
\]
This is \eqref{introrel} with $c_\tau=-\varkappa\varrho_\tau/C_0$.

\subsection{Where the inputs enter}

\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=4pt]
\item Potential automorphy \cite{blggt} and Brauer induction
give the continuation, the functional equations and the
behaviour on $\Rea s\ge1$ of the products
$L(s,\pi\times\tau)$ and of the second moments of $\pi$
(Lemmas~\ref{mixed} and~\ref{edge}).
\item The joint prime estimates of \cite{Go} are used only in
Proposition~\ref{goel}, to exclude poles of
$\Lambda(s,\pi\times\tau)$ in the open strip for $\tau$
ramified at $\qq$. Theorem~\ref{twists} is independent of
them. It takes the absence of these poles as its hypothesis.
\item Brumley's bound \cite{Br} enters through Lemma~\ref{edge}.
\item The supercuspidal place $\la$ realizes the systems in
abelian varieties with real multiplication
(Lemma~\ref{realmult}), as required in \cite{Go}, and it
excludes characters from the definite quaternion space of
Section~\ref{definite}.
\item The converse theorem is used once, at the end of
Section~\ref{reduction}.
\end{itemize}

\noindent The logical structure is as follows.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rcl}
Theorem~\ref{serre} &$\Longleftarrow$&
   Proposition~\ref{initial}, Theorem~\ref{detector}\\
Theorem~\ref{detector} &$\Longleftarrow$&
   Proposition~\ref{goel}, Theorem~\ref{twists}, Theorem~\ref{converse}\\
Theorem~\ref{twists} &$\Longleftarrow$&
   Lemma~\ref{fe}, Proposition~\ref{constant}\\
Lemma~\ref{fe} &$\Longleftarrow$&
   Lemma~\ref{mixed}, Section~\ref{localfactors}\\
Proposition~\ref{constant} &$\Longleftarrow$&
   Corollary~\ref{hecke}, Proposition~\ref{error},
   Lemmas~\ref{edge} and~\ref{local}
\end{tabular}
\end{center}

\subsection{Notation for Part B}

For the reader's convenience we list the main objects of
Sections~\ref{reduction}--\ref{end}.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=4pt]
\item $F$, $d=[F:\Q]$, $\pi$: the field after soluble base
change and the local parameters of $r|_{G_F}$. The bad
places are $R=S\cup\ram$, Steinberg on $S$ and
supercuspidal on $\ram$. We put
$H=D_F^4\prod_{v\in R}Q_v^2$ and $h=\sqrt H$.
\item $\qq$, $q$, $\varpi$: the auxiliary prime, its norm and
a balanced generator. The comparison family is $\cF_\qq$,
its members unramified at $\qq$ form $\cF^0$, and
$\nep(\tau)=m(\tau)/(VB_q)$ are the weights
(Sections~\ref{reduction} and~\ref{definite}).
\item $\lambda_\sigma(\n)$: normalized Hecke eigenvalues of
$\sigma=\pi$ or $\tau$, bounded by the divisor function
$d_F(\n)$.
\item $b(\n)$, $b_\mm(\n)$: the identity terms of the trace.
$E_q(\n)$, $E^\mm_q(\n)$: the remaining terms, supported
on $\Nn\gg q^2$ (Section~\ref{definite}).
\item $\Arch$, $L_R$, $U_\tau$: the archimedean factor, the
factor at $R$ and the reciprocal polynomial at $\qq$
(Section~\ref{localfactors}).
\item $\Theta^\mm_q$, $\Phi$, $J$: the weighted average, its
kernel and the Mellin transform of the identity term.
$C_0$ is the residue of $J$ at zero (Section~\ref{end}).
\item $\varrho_\tau$: the residue of $L(s,\pi\times\tau)$ at
$s=1$. Finally $\varkappa=h\,\Arch(1)/V$ and
$c_\tau=-\varkappa\varrho_\tau/C_0$.
\end{itemize}

\section{A modularity criterion in weight two}\label{reduction}

Write $G_E$ for the absolute Galois group of a number field
$E$ and $Q_v=\Nm v$ for the absolute norm of a finite place.
We use arithmetic Frobenius on Tate modules, with
$\eps_p$ of Hodge--Tate weight $-1$. A representation of
parallel weight two is de Rham with labelled weights
$\{-1,0\}$ everywhere above $p$. Modularity means agreement
with a cuspidal Hilbert eigenform, allowing a Tate twist.
Strong irreducibility means absolute irreducibility on
every open subgroup.

\begin{thm}\label{detector}
Let $K$ be totally real, $p$ any prime and
$r:G_K\to\GL_2(\bQ_p)$ a continuous, finitely ramified,
absolutely irreducible representation of parallel weight two.
Suppose the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The determinant is $\eps_p\nu$ with $\nu$ of finite
order and totally even.
\item The restriction to a totally real finite Galois
extension of $K$ is modular.
\item At a place $\la\nmid 2p$ the character $\nu$ is trivial
and the Weil parameter is an irreducible tame induction
from the unramified quadratic extension.
\end{enumerate}
Then $r$ is modular over $K$.
\end{thm}

The local condition serves two purposes. It realizes $r$
in a Tate module, and it excludes characters from the
definite quaternion space used below. It need not survive
over the field of potential modularity.

\subsection{Local parameters and a soluble extension}

\emph{Strong irreducibility.}
We may assume $r$ strongly irreducible. Otherwise its
restriction to some open normal subgroup is semisimple
and reducible. The two characters are distinct since the
weights are distinct. The image permutes the two lines
transitively, so $r$ is induced from a character of a
quadratic extension. The character is geometric and hence
comes from an algebraic Hecke character by class field
theory. No real place splits in the quadratic extension,
since the weights of an algebraic character at its real
places are equal by the unit theorem. A split place
would give a repeated weight. Thus the extension is CM.
Cyclic automorphic induction \cite{AC} gives a cuspidal
Hilbert form, with the required infinity type by regularity.

\emph{Local parameters.}
Let $T/K$ be a field of modularity as in the theorem.
Fix an identification $\bQ_p\simeq\C$. At every finite
place the Frobenius-semisimplified Weil--Deligne parameter,
including its monodromy, is that of a Hilbert form over a
field with the same completion. In fact, for a place of
$T$ above the given one let $J$ be its decomposition group.
The extension $T/T^J$ is soluble since finite local Galois
groups are soluble. The completion in $T^J$ at the place
below the chosen one equals the original local field.
Apply \cite[Lemma~2.2.2]{blggt} and local--global
compatibility for Hilbert forms \cite{Saito},
\cite[(1) and Theorem~1]{Ski}. With the geometric
Frobenius convention of those statements one uses
the dual of our representation. Purity gives temperedness
in unitary normalization, in which the arithmetic roots
at good places are divided by $\sqrt{Q_v}$.

\emph{The soluble extension.}
Use a soluble totally real Galois extension $F/K$
containing the field cut out by $\nu$, split at $\la$.
At every other bad place, including the places above $p$,
arrange that inertia in the Weil part becomes trivial.
If monodromy is nonzero, after killing $\nu$ the unitary
parameter is a quadratic twist of Steinberg, and we kill
the sign as well. These conditions require only finite local
extensions since the Weil part has finite inertia. Take
their local normal closures and apply
\cite[Lemma~A.2.1]{blggt}, specifying splitting also at
all real places, then compose with the field of $\nu$.
The restriction to $F$ is modular over $FT$ by soluble
base change from $T$. Modularity over $F$ would imply
modularity over $K$ by soluble descent.

\emph{The parameters over $F$.}
Write $\pi$ for the unitary parameters of $r|_{G_F}$,
now of trivial central character. They are Steinberg at a
finite set $S$, possibly empty, and depth-zero supercuspidal
at the nonempty set $\ram$ of places over $\la$. All other
finite parameters are unramified. At every real place use
the discrete series parameter of weight two.

\subsection{The comparison family}

Put $d=[F:\Q]$, $R=S\cup\ram$ and let $D_F$ be the absolute
discriminant. A superscript $R$ on an Euler product omits
the factors at these finite places. Coprimality with $R$
means coprimality with their product.

Take degree-one principal primes $\qq$ outside $R$ of
norm $q$ tending to infinity. These exist by splitting in
the normal closure of the Hilbert class field. By the unit
theorem we may use generators $\varpi=\varpi_\qq$ with
$|i(\varpi)|\asymp_F q^{1/d}$ at all real embeddings $i$.
For each $\qq$ take all cuspidal Hilbert representations
$\tau$ with trivial central character, discrete series of
weight two at infinity, the same components as $\pi$ at
$R$, unramified outside $R\cup\{\qq\}$ at finite places,
and admitting invariants by the kernel $\Kq$ of reduction
at $\qq$. All such $\tau$ are taken in unitary normalization.

At a good place with unitary roots $\alpha,\alpha^{-1}$
put
\[
        \lambda_\sigma(v^j)=\sum_{b=0}^j\alpha^{j-2b},
                    \qquad \sigma=\pi\ \text{or}\ \tau .
\]
Extend to good ideals by multiplicativity. Thus
$|\lambda_\sigma(\n)|\le d_F(\n)$, the number of ideal
divisors of $\n$. The forms $\tau$ are tempered by purity
and local--global compatibility.

We write $\cF_\qq$ for this family. Its members unramified
at $\qq$ are the cuspidal $\tau$ as above which are
unramified outside $R$. They form a finite set $\cF^0$,
which does not depend on $\qq$.

\subsection{From products to twists}\label{sstwists}

Write $\Lambda(s,\pi\times\tau)$ for the completed function
in unitary normalization, and $L(s,\cdot)$ for a product
of finite factors. For $\tau\in\cF^0$ the function
$L(s,\pi\times\tau)$ has at most a simple pole at $s=1$,
by Lemma~\ref{mixed} below. We write
\[
        \varrho_\tau=\Res_{s=1}L(s,\pi\times\tau).
\]
By a Hecke character of $F$ we mean a continuous
homomorphism $\omega:F^\times\backslash\A_F^\times\to\C^\times$,
unitary or not. Fix a nontrivial additive character
$\psi=\prod_v\psi_v$ of $\A_F/F$. For $\sigma=\pi$ or
$\sigma\in\cF^0$ let
\[
  \Lambda(s,\sigma\otimes\omega)=\prod_vL(s,\sigma_v\otimes\omega_v),
  \qquad
  \eps(s,\sigma\otimes\omega)=\prod_v\eps(s,\sigma_v\otimes\omega_v,\psi_v)
\]
be the products over all places of the local factors of
\cite{JL}. The first converges absolutely for $\Rea s$
sufficiently large, by temperedness. For an ideal $\mm$
prime to the conductor of $\omega$ we write $\omega(\mm)$
for the product of the values $\omega_v(\varpi_v)^{\ord_v\mm}$
at uniformizers.

\begin{thm}\label{twists}
Suppose $r$ is strongly irreducible. Suppose that there are
primes $\qq$ as above, of arbitrarily large norm, such that
$\Lambda(s,\pi\times\tau)$ has no pole in $0<\Rea s<1$ for
every $\tau\in\cF_\qq$ ramified at $\qq$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are constants $\varkappa>0$ and $C_0\ne0$,
independent of $\mm$, such that
\begin{equation}\label{rel}
   \lambda_\pi(\mm)=\sum_{\tau\in\cF^0}c_\tau\,\lambda_\tau(\mm),
   \qquad c_\tau=-\frac{\varkappa\,\varrho_\tau}{C_0},
\end{equation}
for every integral ideal $\mm$ prime to $R$.
\item For every Hecke character $\omega$ of $F$ and
$\Rea s$ sufficiently large,
\begin{equation}\label{reltw}
   \Lambda(s,\pi\otimes\omega)
      =\sum_{\tau\in\cF^0}c_\tau\,\Lambda(s,\tau\otimes\omega).
\end{equation}
Consequently $\Lambda(s,\pi\otimes\omega)$ extends to an
entire function, bounded in vertical strips, and
\[
   \Lambda(s,\pi\otimes\omega)
     =\eps(s,\pi\otimes\omega)\,\Lambda(1-s,\pi\otimes\omega^{-1}).
\]
\end{enumerate}
\end{thm}

The constants are given in Section~\ref{end}. The hypothesis
concerns only the members ramified at $\qq$, at an
unbounded sequence of levels. No condition on poles in the
open strip is needed for the fixed finite family $\cF^0$.
The conclusion concerns all Hecke characters, of finite
order or not. We prove part (a) in
Sections~\ref{definite}--\ref{end}, using the meromorphic
continuation and the bounds on the line one of
Section~\ref{rs}. This proof is independent of \cite{Go}.

\begin{proof}[Proof that \textup{(a)} implies \textup{(b)}]
Let $\mathfrak f$ be the conductor of $\omega$. Multiply
\eqref{rel} by $\omega(\mm)(\Nm\mm)^{-s}$ and sum over the
ideals $\mm$ prime to $R\mathfrak f$. By the definition of
the $\lambda_\sigma$ this is the identity \eqref{reltw}
for the Euler products over the finite places outside
$R\mathfrak f$. At a place $v\mid\mathfrak f$ outside $R$
all the local factors are one, since $\pi_v\otimes\omega_v$
and $\tau_v\otimes\omega_v$ are principal series of two
ramified characters. At $v\in R$ and at the real places
$\tau_v\simeq\pi_v$. This proves \eqref{reltw}.

Each $\tau\in\cF^0$ is cuspidal and self-dual. By Hecke's
theory in the form of \cite[\S11]{JL} the function
$\Lambda(s,\tau\otimes\omega)$ is entire, bounded in
vertical strips, and equal to
$\eps(s,\tau\otimes\omega)\Lambda(1-s,\tau\otimes\omega^{-1})$.
We claim that
$\eps(s,\tau_v\otimes\omega_v,\psi_v)=\eps(s,\pi_v\otimes\omega_v,\psi_v)$
at every place. This is clear at $R$ and at the real
places. At the other places both representations are
unramified principal series $\pi(\mu,\mu^{-1})$, with local
constant
$\eps(s,\mu\omega_v,\psi_v)\,\eps(s,\mu^{-1}\omega_v,\psi_v)$.
An unramified twist by $\mu$ multiplies the constant of
$\omega_v$ by a power of $\mu(\varpi_v)$ whose exponent
depends only on $\omega_v$ and $\psi_v$. The two powers
cancel, and the product is $\eps(s,\omega_v,\psi_v)^2$
in both cases. Now apply \eqref{reltw} to $\omega$ and
to $\omega^{-1}$, with the same constants $c_\tau$.
\end{proof}

\subsection{The converse theorem}

The following is the converse theorem of Weil
\cite{We1,We2} in the adelic form of Jacquet and Langlands,
specialized to trivial central character.

\begin{thm}[{\cite[Theorem~11.3]{JL}}]\label{converse}
Let $\Pi=\bigotimes_v\Pi_v$ be an irreducible admissible
representation of $\GL_2(\A_F)$ with trivial central
character. Suppose every $\Pi_v$ is infinite-dimensional,
and unramified and tempered for almost all $v$. Suppose
that for every Hecke character $\omega$ of $F$ the Euler
product $\Lambda(s,\Pi\otimes\omega)$ extends to an entire
function, bounded in vertical strips, and satisfies
\[
   \Lambda(s,\Pi\otimes\omega)
     =\eps(s,\Pi\otimes\omega)\,\Lambda(1-s,\Pi\otimes\omega^{-1}).
\]
Then $\Pi$ is a cuspidal automorphic representation.
\end{thm}

Here we used that the contragredient of $\Pi$ is $\Pi$
itself. The twists by the nonunitary characters are shifts
of the others. For $d>1$ the unitary Hecke characters
include characters whose archimedean components
$|x_v|^{it_v}$ have unequal exponents $t_v$. These are not
algebraic, and the theorem requires them.

\subsection{Proof of the criterion}

The hypothesis of Theorem~\ref{twists} holds for every
$\qq$.

\begin{prop}\label{goel}
Let $\qq$ be as above. For every $\tau\in\cF_\qq$ ramified
at $\qq$ the function $\Lambda(s,\pi\times\tau)$ is entire.
\end{prop}

This is proved in Section~\ref{rs} from the joint prime
estimates of \cite{Go}, and it is the only place where they
are used.

\begin{proof}[Proof of Theorem~\ref{detector}]
By the reductions above we may assume that $r$ is strongly
irreducible, and it suffices to prove that $r|_{G_F}$ is
modular. By Proposition~\ref{goel} the hypothesis of
Theorem~\ref{twists} holds. Let $\Pi=\bigotimes_v\pi_v$ be
the irreducible admissible representation of $\GL_2(\A_F)$
with the local parameters of $\pi$. Its central character
is trivial. Its components are infinite-dimensional. They
are tempered unramified principal series outside $R$,
Steinberg at $S$, supercuspidal at $\ram$ and discrete
series of weight two at the real places. By
Theorem~\ref{twists}\,(b) all the hypotheses of
Theorem~\ref{converse} hold, so $\Pi$ is cuspidal
automorphic. It corresponds to a cuspidal Hilbert eigenform
of parallel weight two over $F$, whose Hecke eigenvalues
at the places outside $R$ are the normalized Frobenius
traces of $r|_{G_F}$. Hence $r|_{G_F}$ is modular by
Chebotarev and irreducibility.
\end{proof}

\begin{rem}\label{shortcut}
Part (a) of Theorem~\ref{twists} says more than part (b),
and there are two other ways to conclude from it. Neither
uses Theorem~\ref{converse}.

First, the maps $\mm\mapsto\lambda_\sigma(\mm)$, for
$\sigma=\pi$ or $\sigma\in\cF^0$, are characters of the
algebra generated by the Hecke operators at the places
outside $R$. Indeed they are multiplicative on coprime
ideals and satisfy the same recursion on prime powers.
The characters of the $\tau\in\cF^0$ are distinct by strong
multiplicity one, and distinct characters of a commutative
algebra are linearly independent. Hence \eqref{rel} forces
$\lambda_\pi=\lambda_{\tau_0}$ for one $\tau_0\in\cF^0$,
with $c_{\tau_0}=1$ and all other coefficients zero.

Secondly, \eqref{rel} at $\mm=(1)$ reads
$\sum_\tau c_\tau=1$. Hence some residue $\varrho_{\tau_0}$
is nonzero, and Lemma~\ref{mixed}\,(b) identifies the
Galois representations of $\pi$ and $\tau_0$. This is the
shortest route to Theorem~\ref{detector}. It needs only
the case $\mm=(1)$ of Sections~\ref{definite}--\ref{end},
in which $b_\mm=b$ and $\gamma_\mm=1$. Corollary~\ref{hecke},
Lemma~\ref{local} and the dependence on $\mm$ in
Section~\ref{means} can then be ignored.

We have kept the formulation (b) and the converse theorem
for the following reason. In this form the result is an
assertion about $L$-functions alone. Holomorphy of the
products of $\pi$ with a family of forms on $\GL_2$ implies
that the twists of $\pi$ by all characters of $\GL_1$ are
entire, with the bounds and the functional equations
required by the classical criterion.
\end{rem}

Sections~\ref{rs}--\ref{end} are organized as follows.
Section~\ref{rs} collects what potential automorphy gives
for the $L$-functions attached to $\pi$, and proves
Proposition~\ref{goel}. Section~\ref{definite} computes the
averages of Hecke eigenvalues over $\cF_\qq$ by a definite
trace. Section~\ref{means} bounds its nonidentity terms.
Section~\ref{end} proves Theorem~\ref{twists}\,(a).

\section{Analytic properties of the products}\label{rs}

This section contains what is known about the $L$-functions
attached to $\pi$ before any information in the open
critical strip is used. We first realize the systems in
abelian varieties with real multiplication. We then
establish the continuation of the mixed products and their
behaviour on $\Rea s\ge1$ (Lemma~\ref{mixed}), and the
bounds on the line one for the second moments of $\pi$
(Lemma~\ref{edge}). Finally we prove
Proposition~\ref{goel} using the joint prime estimates.

\subsection{Real multiplication}

Fix a place $u\in\ram$, necessarily away from $p$.
Apply the decomposition-group argument of
Section~\ref{reduction} to $FT/F$ at $u$.
The resulting Hilbert form has a supercuspidal component
at the place with completion $F_u$. Thus
\cite[Lemma~9.4.3]{sno} puts the restricted representation
in the rational Tate module of an abelian variety.
Restriction of scalars and Frobenius reciprocity do the
same over $F$ for $r|_{G_F}$. The cited lemma applies to
each $\tau$ over $F$ itself. Its associated $p$-adic
representation in the Tate module convention is irreducible
already at $u$ by the irreducibility of the Weil parameter.
We verify the real multiplication assertion.
\begin{lem}\label{realmult}
Let $F$ be totally real. Suppose that an absolutely irreducible
representation $V$ of dimension two with determinant $\eps_p$
occurs in $V_p(B)\otimes_{\Q_p}\bQ_p$ for an abelian variety $B/F$.
Then there is a simple factor $A/F$ up to isogeny for which
$E=\End_F^0(A)$ is a totally real field of degree $\dim A$, fixed
by Rosati, and $V$ is the plane at one embedding of $E$.
\end{lem}
\begin{proof}
Choose an $F$-simple factor $A$ contributing $V$. Put
$D=\End_F^0(A)$ and initially write $E$ for its centre and
$h^2=[D:E]$. The algebra $D$ is a division algebra. Set
$H=H_1(A(\C),\Q)$ using one real embedding of $F$. By comparison
and Faltings' isogeny theorem, the commutant of $G_F$ after scalar
extension is
\[
             D\otimes_{\Q}\bQ_p
                  =\prod_{\sigma:E\hookrightarrow\bQ_p}
                                  M_h(\bQ_p).
\]
The representation is semisimple. The summand belonging to the
embedding giving $V$ therefore consists of $h$ copies of $V$.
As $H$ is an $E$-vector space, its rank over $E$ is $2h$.

Real conjugation commutes with $D$. On the specified summand it
has eigenvalues $1,-1$ with multiplicities $h,h$ by the determinant.
Thus the positive eigenspace on $H$ has dimension $h$ over $E$.
It is a nonzero vector space over $D$, so $h^2$ divides $h$.
Consequently $h=1$, $D=E$, and $[E:\Q]=\dim A$.

We justify that $E$ itself is totally real. At a good place
$v\nmid p$, the traces on the different planes are the images of one
element $a_v\in E$. Indeed composing Frobenius on the special fibre
with endomorphisms from an $E$-basis over $\Q$ gives rational traces,
and the trace pairing recovers $a_v$. Applying the same argument
to Frobenius squared gives the determinants in $E$. Since the
determinant on the specified plane is $Q_v$, this is true on all
planes. The Weil bounds in their equality form give two eigenvalues
of modulus $\sqrt{Q_v}$ and product $Q_v$, so every conjugate of
$a_v$ is real.

The $a_v$ generate $E$. Otherwise two embeddings agreeing on the
subfield they generate would give isomorphic planes by Chebotarev
and semisimplicity. An intertwiner between the two summands
contradicts the displayed commutant. Hence $E$ is totally real.
The positive involution defined by any $F$-polarization fixes it
pointwise. Indeed on $E\otimes\R$ a permutation interchanging two
real factors violates positivity on their difference of idempotents.
\end{proof}

In particular both planes belong to regular irreducible
weakly compatible systems. Indeed all coefficient planes
are irreducible by the same commutant calculation and the
good polynomials were just verified. The Tate modules are
de Rham and crystalline at good reduction in the matching
characteristic. The weights on every plane are $-1,0$ by
the determinant. The systems are irreducible on restriction
to any totally real extension. Otherwise the two constituent
characters would be Tate twists of finite characters, by
the unit theorem applied to the labelled weights, contrary
to purity of odd weight.

For $\pi$ every coefficient plane is strongly irreducible.
If an open normal subgroup acts by scalars, the weights
coincide. If its restriction is a sum of distinct characters,
the action on the two lines gives a quadratic self-twist.
Such a twist would persist on the original plane by
compatibility, contradicting strong irreducibility. The
derived group of the connected algebraic monodromy group
thus contains $\SL_2$, by the classification of connected
reductive subgroups of $\GL_2$.

\subsection{The mixed products}

Write $r_\pi=r|_{G_F}$, and for $\tau\in\cF_\qq$ let
$r_\tau$ be its $p$-adic representation in the Tate module
convention. These are the two planes of the preceding
subsection, both of determinant $\eps_p$.

\begin{lem}\label{mixed}
Let $\tau\in\cF_\qq$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The completed product $\Lambda(s,\pi\times\tau)$ has
meromorphic continuation of finite order and the functional
equation of its local parameters.
\item The function $L(s,\pi\times\tau)$ is holomorphic on
$\Rea s\ge1$, except for a simple pole at $s=1$ when
$r_\pi\simeq r_\tau$. This does not occur for $\tau$
ramified at $\qq$.
\item Let $\varrho_\tau$ be the residue at $s=1$. For fixed
$\tau$ the function $L(s,\pi\times\tau)-\varrho_\tau/(s-1)$
is polynomially bounded on $1\le\Rea s\le 2$.
\end{enumerate}
\end{lem}
\begin{proof}
\emph{Continuation.}
Apply simultaneous potential automorphy
\cite[Theorem~5.4.1]{blggt} to the two regular polarized
rank-two systems. Over a common totally real Galois
extension $T'/F$ both are automorphic. By irreducibility on
totally real restriction and \cite[Lemma~2.2.2]{blggt}
the same holds over the fixed field of any soluble subgroup.
Write the trivial character as
\begin{equation}\label{brauer}
 \mathbf 1=\sum_i e_i \Ind_{H_i}^{\Gal(T'/F)}\eta_i
\end{equation}
by Brauer induction, with $e_i\in\Z$, $H_i$ soluble,
$F_i=(T')^{H_i}$ and $\eta_i$ one-dimensional.

The mixed function is the product with exponents $e_i$
of the automorphic Rankin--Selberg functions of the
restrictions to $F_i$, twisted by $\eta_i$.
Indeed local--global compatibility identifies the local
parameters with restrictions, including monodromy.
For induction, take the monodromy kernel after forming
the tensor. Induction commutes with this kernel and
the Frobenius cycles on inertia invariants give the
upstairs Euler polynomials. For the epsilon factors
use induction in virtual dimension zero and the global
product formula for the induction constants. This proves (a)
by \cite[Theorems~4.1 and 4.2]{Cog}.

\smallskip
\emph{The closed half-plane.}
Each automorphic factor is holomorphic and nonzero on
$\Rea s\ge1$, except for a simple pole at $s=1$ when the
two paired representations over $F_i$ are contragredient.
This is Rankin--Selberg theory \cite[Theorem~4.2]{Cog}
together with the nonvanishing on the line one \cite{Sha}.
An additional twist by $|\det|^{it}$ is excluded for
$t\ne0$ by the central characters at infinity.

If no factor has a pole, the product is holomorphic on
$\Rea s\ge1$. Suppose some factor has a pole. Then the two
planes become isomorphic over $T'$ by comparison at good
primes, since $\eta_i$ dies there and both planes have
determinant $\eps_p$. By strong irreducibility their
intertwining space is a line on which $\Gal(T'/F)$ acts by
a character $\chi$, so that $r_\pi\simeq r_\tau\otimes\chi$.
Neither plane has a nontrivial finite self-twist over any
$F_i$, again by strong irreducibility. Thus the $i$-th
factor has a pole exactly when $\eta_i\,\chi|_{H_i}=1$.
By \eqref{brauer} and Frobenius reciprocity the order of
the pole of $L(s,\pi\times\tau)$ at $s=1$ is
\[
  \sum_i e_i\,\big\langle\eta_i,\chi^{-1}|_{H_i}\big\rangle_{H_i}
     =\big\langle\mathbf 1,\chi^{-1}\big\rangle_{\Gal(T'/F)}
          \in\{0,1\}.
\]
Hence there is a pole only if $\chi=1$, and then it is
simple. Conversely, if $r_\pi\simeq r_\tau$ the factors
with $\eta_i=1$ have poles and the same count applies with
$\chi=1$. For $\tau$ ramified at $\qq$ the Weil--Deligne
parameters of the two planes at $\qq$ differ, by
local--global compatibility, so the planes are not
isomorphic. This proves (b).

\smallskip
\emph{The bound.}
For $|\Im s|\ge1$ apply the argument of Lemma~\ref{edge}
below with fixed conductors and varying height to each
finite factor, also for negative exponents. The remaining
part of the strip is compact, and the function in (c) is
holomorphic there by (b).
\end{proof}

\subsection{Bounds on the line one}

In unitary normalization put $\pi_0=1$, $\pi_1=\pi$ and
$\pi_2=\Ad\pi=\Sym^2\pi$. At a good place their traces are
\[
  a_0(v)=1,\qquad a_1(v)=\lambda_\pi(v),\qquad
  a_2(v)=\lambda_\pi(v)^2-1 .
\]
For a quadratic character $\chi$ put
$D_\chi=2+\Nm\cond_\chi$, where $\cond_\chi$ is the conductor.
We require only quadratic characters of totally imaginary
extensions of $F$.

\begin{lem}\label{edge}
The function $L^R(s,\pi_2)$ is holomorphic, nonzero
and polynomially bounded on $1\le\Rea s\le2$. For
$0\le j\le2$ and real $1<\sigma\le2$,
\begin{align}
  \log |L^R(\sigma,\pi_j\times\pi_j)|
       &=\log\frac1{\sigma-1}+O(1),\label{line1}\\
  \log |L^R(\sigma,(\pi_j\times\pi_j)\otimes\chi)|
       &=O(\log D_\chi).\label{line2}
\end{align}
\end{lem}
\begin{proof}
The trace-zero adjoint system is regular, orthogonal
with multiplier one and irreducible on open subgroups
since the derived group contains $\SL_2$.
Apply \cite[Theorem~5.4.1]{blggt} and \eqref{brauer} again,
now with a single extension for $\pi_1,\pi_2$, independent
of $\chi$. We have unitary self-dual cuspidal representations
$\pi_{j,i}$ over $F_i$, including the trivial character
for $j=0$. For these bounds one may omit any fixed
finite set in applying the Euler product identities,
since the local factors and their inverses are bounded
on the strip by temperedness.
None has a nontrivial finite self-twist, by
Schur's lemma on the kernel of the twist. For \eqref{line1}
only $\eta_i=1$ gives a pole. Its total multiplicity
is $\sum_{\eta_i=1}e_i=1$ by Frobenius reciprocity.
For \eqref{line2} the character $\eta_i\chi|_{G_{F_i}}$
is nontrivial since $\eta_i$ is totally even and $\chi$
totally odd.

We give the bounds for negative exponents in \eqref{brauer}
as well. The factors in \eqref{line2} over $F_i$ have
analytic conductor bounded by a fixed power of $D_\chi$
at bounded height. This follows by restriction of the
quadratic discriminant and the fixed local parameters,
since ramified twisting at good places multiplies the
character conductor exponent by the degree of the product.
For each full finite Rankin--Selberg function $B(s)$ in
\eqref{line2}, Brumley's bound \cite[Theorem~5]{Br} gives
\[
                |B(1)|\gg D_\chi^{-C}.
\]
Convexity and Cauchy's estimate bound $B$ and $B'$ by
$O(D_\chi^C)$ on $[1,2]$. Thus an inverse polynomial
lower bound persists for $0\le\sigma-1\le cD_\chi^{-C'}$
with $C'$ large. Beyond this interval absolute convergence
and temperedness give $|B(\sigma)|^{-1}\le
\zeta_{F_i}(\sigma)^{(j+1)^2}$. These bounds prove
\eqref{line2}. The identical argument for the standard
functions of $\pi_{2,i}\otimes\eta_i$ paired with the
trivial character, using $2+|\Im s|$ in place of
$D_\chi$, gives the assertion about $L^R(s,\pi_2)$.
\end{proof}

\subsection{Excluding poles for unequal systems}

\begin{proof}[Proof of Proposition~\ref{goel}]
Let $\tau\in\cF_\qq$ be ramified at $\qq$. As in the proof
of Lemma~\ref{mixed} the planes $r_\pi$ and $r_\tau$ are
irreducible and not isomorphic.
Use \cite[Proposition~2.1]{Go} on the two
objects supplied by Lemma~\ref{realmult}, with symmetric
rigidified ample lines from polarizations over $F$. It
gives two determinant-one unitary planes for a common
compact group, matching the normalized Frobenius
polynomials at the retained places. The matching holds
pointwise, simultaneously and hence also for the power
traces on the tensor.

The tensor has no fixed vectors. Indeed some good place
outside any finite exclusion has different traces, by
Chebotarev and semisimplicity. Two
determinant-one matrices with different traces have no
reciprocal pair of eigenvalues. Their tensor therefore
has no eigenvalue one. By \cite[Corollary~2.3]{Go}
the finite mixed function $B(s)$ after the indicated
omissions is a holomorphic unit in $\Rea s>1/2$.

We recall the boundary argument from \cite[\S4.3]{Go}
to specify the strength of the analytic input. With $b(v,j)$
the trace of the $j$-th power on the indicated representation,
$y=j\log Q_v$ and $\xi\in\R$ fixed, the same corollary gives
\[
 P_\xi(X)=\sum_{y<X}(X-y)(\log Q_v)b(v,j)e^{-y/2-i\xi y},
                  \qquad \Rea P_\xi(X)\ll 1+X .
\]
Its unsmoothed prime bound and partial summation give
$P_\xi(X)=O((1+X)^4)$. Hence for real $z>0$,
\[
 -\frac{B'}{B}(1/2+z+i\xi)=
          z^2\int_0^\infty P_\xi(X)e^{-zX}\,dX .
\]
The identity holds first in absolute convergence and then
by holomorphy using the polynomial bound. The real part is
bounded above as $z\downarrow0$, whereas a pole of order
$m>0$ would give $m/z+O(1)$. The omitted factors and
archimedean factors are holomorphic units in $\Rea s>0$
by temperedness. Thus $\Lambda(s,\pi\times\tau)$ is
holomorphic on $\Rea s\ge1/2$. Self-duality and the
functional equation give holomorphy also to the left of
the line.
\end{proof}

The proof applies to every $\tau\in\cF_\qq$ whose plane is
not isomorphic to that of $\pi$. We shall not need this.

\section{The Hilbert forms at the auxiliary level}\label{definite}

We realize the family $\cF_\qq$ on a definite quaternion
algebra and compute the averages of Hecke eigenvalues which
occur in Section~\ref{end}. Two features of the result are
used later. The identity contributes the explicit term
$b(\n)$, and all other terms are supported on
$\Nn\ge c_0q^2$, where they are indexed by the values of
quadratic polynomials $t^2+\beta\varpi^2$.

Let
\[
  B_q=|\PGL_2(\F_q)|=q(q^2-1),\qquad
  m(\tau)=\dim\tau_\qq^{\Kq},\qquad
  \nep(\tau)=m(\tau)/(V B_q),
\]
where the constant $V>0$ is specified below. Write
$b(\n)=\us_{\n\ {\rm a\ square}}/\sqrt{\Nn}$.

\begin{prop}\label{actual}
For large $q$ the weights $\nep$ have total mass one.
For any fixed $\n$ prime to $R$ we have
\begin{equation}\label{specialaverage}
  \sum_{\tau_\qq\ {\rm special,\ unramified\ twist}}
      \nep(\tau)\lambda_\tau(\n)
               =\frac{b(\n)}{q+1}+O_{\n}(q^{-2}).
\end{equation}
For varying ideals prime to $R\qq$ one has
\begin{equation}\label{acttr}
  \sum_\tau\nep(\tau)\lambda_\tau(\n)=b(\n)+E_q(\n).
\end{equation}
The error is zero for $\Nn<c_0q^2$ with $c_0>0$ fixed.
For $\Nn\le Yq^2$, $Y\ge1$, its absolute value is bounded by
$C/\sqrt{\Nn}$ times the number of occurrences of $\n$
in the following lists, with constants depending on the
fixed data.
\begin{itemize}
\item Choose an ideal $\frb$ in a fixed finite set of
integral ideals and a totally positive $\beta\in\OO_F$ with
$i(\beta)\ll Y^{1/d}$ at all real places.
\item Take $t\in\OO_F$ in the box
$|i(t)|\ll Y^{1/(2d)}q^{1/d}$. Retain $\n$ if
\begin{equation}\label{norms}
                 (t^2+\beta\varpi^2)=\frb\,\n .
\end{equation}
\end{itemize}
There are at most polynomially many lists in $1+Y$,
including repetitions.
\end{prop}

\begin{proof}
\emph{The quaternionic space.}
Let $D/F$ be the quaternion algebra ramified at all real
places and at $S$, adding one place of $\ram$ to the
ramification set if needed for parity. Put
$G=D^\times/F^\times$. Let $U$ be the product of $G(F_v)$
at the ramified finite places and $\PGL_2(\OO_v)$ at
the other finite places, of volume one.

Take the trivial representation of the compact group at
each $v\in S$. At $v\in\ram$ use the finite cuspidal type
if $D$ splits there and the Jacquet--Langlands transfer
of $\pi_v$ otherwise. Use the character evaluated on the
inverse at these places. This counts multiplicities,
since the character test is the isotypic projector divided
by the dimension. The finite cuspidal type occurs once
and determines the local representation with the given
central character. Indeed in the depth-zero construction
one extends the type to the product of the centre and the
maximal compact by that character and compactly induces.
Equivalently Frobenius exchanges the inertia lines and
its square is fixed by the determinant. Write $e$ for
the product of the dimensions of the fixed compact types.
No character through the reduced norm occurs because of
$\ram$. By Jacquet--Langlands \cite{JL} and multiplicity
one, the resulting spectrum with trivial factor at infinity
and level $\Kq$ at $\qq$ is precisely our family.

\emph{The Hecke tests.}
At each $v^j\Vert\n$ use the pushforward of the integral
determinant shell of valuation $j$, multiplied by $Q_v^{-j/2}$.
Use units of volume one in the centre. The pushforward
before normalization is one if the projective matrix
has an integral representative of determinant valuation
$j$ and zero otherwise, since the central multipliers
then have a single valuation. Its normalized trace is
$\lambda_\tau(v^j)$ by the spherical calculation.
Take $B_q\us_{\Kq}$ at $\qq$ and the remaining compact
unit tests.

\emph{The trace.}
For the product $f$ of the tests the trace on this compact
quotient is
\begin{equation}\label{quat}
 \sum_a\frac{1}{|\Gamma_a|}\sum_{\gamma\in G(F)}
                       f(g_a^{-1}\gamma g_a),\qquad
 \Gamma_a=G(F)\cap g_aUg_a^{-1},
\end{equation}
where $g_a$ represent $G(F)\backslash G(\A_f)/U$.
This follows by integrating the diagonal of the convolution
kernel. The inner sum is constant on each compact orbit
by invariance under conjugation by $U$. The sets of
representatives and stabilizers are finite by definiteness.
Put $V=e\sum_a|\Gamma_a|^{-1}$. The identity in
\eqref{quat}, divided by $V B_q$, contributes exactly
$b(\n)$, since a scalar has even determinant valuation.

\emph{Fixed ideals.}
For fixed $\n$ only finitely many $\gamma$ can contribute
even with the full compact at $\qq$. Choose $g_a$ trivial
outside a fixed finite set. Every nonidentity $\gamma$ has
regular semisimple reduction for all sufficiently large $q$.
Indeed its discriminant is nonzero since $D$ is a division
algebra. Thus the nonidentity terms vanish for $\Kq$ and
fixed $\n$. In particular the mass is one.

\emph{The special average.}
To prove \eqref{specialaverage}, replace the test at $\qq$
by $q$ times the difference of the finite Steinberg and
trivial characters. The permutation representation on the
residue projective line is $1\oplus\St$, so this difference
of multiplicities equals the Iwahori dimension minus
twice the spherical dimension. It is one precisely for
an unramified twist of the special representation, and zero
on every other generic representation. For the selected
representations $m(\tau)=q$, by reduction of the Steinberg
model. At the identity the value of the test is $q(q-1)$,
giving $q(q-1)/B_q=1/(q+1)$. On regular semisimple classes
it is $O(q)$, by the number of fixed lines. This gives
the stated error.

\emph{The nonidentity terms.}
It remains to count the nonidentity terms for varying
$\n$. We give the integral details to track the scale
in \eqref{norms}. For each $a$ the local orders conjugated
by $g_a$ give a fixed order in $D$. For a representative
$g\in D^\times(F)$ of $\gamma$ one has
\[
           (\nrd g)=\n\,\mathfrak e\,\mathfrak c^2,
\]
where $\mathfrak e$ is one of finitely many squarefree
ideals supported on the finite ramification set of $D$.
This follows from the determinant valuations at split
places, choosing the parities at ramified places. Rescale
$g$ by $F^\times$ so that $\mathfrak c$ is one of fixed
integral ideal class representatives. Then $g$ is integral
in the fixed order. Indeed at a split place dividing
$\mathfrak c$ one can divide by the local scalar of that
valuation and still have the required integral representative.
At a division place integrality is detected by the norm.
Rescale by a unit to make
$i(\nrd g)\asymp(\Nn)^{1/d}$ for every $i$.
The norm form is positive definite at every real place.

Put $t=\trd g$ and $z=2g-t$. For all sufficiently large $q$,
the ideals $\mathfrak e,\mathfrak c$ are prime to $\qq$.
Scalar reduction implies $z=\varpi z_0$ with $z_0$ in
the trace-zero lattice of this order. A nonidentity
element has $z_0\ne0$, and
\[
       4\nrd g=t^2+\varpi^2\nrd z_0.
\]
Thus $\Nn\gg q^2$ by positivity and
$\Nm(\nrd z_0)\ge1$. In the stated range $t$ has the
indicated bounds and the real coordinates of $z_0$
are $O(Y^{1/(2d)})$. There are at most polynomially many
such $z_0$ by lattice counting. For each of them take
$\beta=\nrd z_0$ and $\frb=(4)\mathfrak e\mathfrak c^2$.
The pair $t,z_0$ recovers $g$, and every normalized
summand has absolute value $\ll1/\sqrt{\Nn}$. This proves
all the assertions.
\end{proof}

We shall use these identities with a Hecke operator inserted.
For integral ideals $\mm,\n$ put
\[
  b_\mm(\n)=\sum_{\mathfrak d\mid(\mm,\n)}b(\mm\n\mathfrak d^{-2}),
  \qquad
  E^\mm_q(\n)=\sum_{\mathfrak d\mid(\mm,\n)}E_q(\mm\n\mathfrak d^{-2}).
\]
Thus $b_{(1)}=b$, and $b_\mm(\n)$ vanishes unless $\mm\n$ is
a square.

\begin{cor}\label{hecke}
Let $\mm$ be an integral ideal prime to $R$ and let
$\qq\nmid\mm$. For ideals $\n$ prime to $R\qq$,
\begin{equation}\label{wtr}
  \sum_\tau\nep(\tau)\lambda_\tau(\mm)\lambda_\tau(\n)
         =b_\mm(\n)+E^\mm_q(\n),
\end{equation}
and $E^\mm_q(\n)=0$ for $\Nn<c_0q^2/\Nm\mm$. For fixed
$\mm$ and $\n$ prime to $R$,
\begin{equation}\label{wspecial}
  \sum_{\tau_\qq\ {\rm special,\ unramified\ twist}}
      \nep(\tau)\lambda_\tau(\mm)\lambda_\tau(\n)
               =\frac{b_\mm(\n)}{q+1}+O_{\mm,\n}(q^{-2}).
\end{equation}
\end{cor}
\begin{proof}
Since the central characters are trivial, the Hecke relation
at ideals prime to $R\qq$ is
\[
  \lambda_\tau(\mm)\lambda_\tau(\n)
     =\sum_{\mathfrak d\mid(\mm,\n)}\lambda_\tau(\mm\n\mathfrak d^{-2}).
\]
Apply \eqref{acttr} and \eqref{specialaverage} to each
ideal $\mm\n\mathfrak d^{-2}$.
\end{proof}

\section{Hecke coefficients on the quadratic norms}\label{means}

We prove the estimate that permits a sum at the scale
$q^2$, precisely where noncentral terms first occur in
\eqref{acttr}. The required saving is qualitative, but
we give a logarithmic bound to separate it from the
growth of the divisor function.

\begin{prop}\label{error}
Fix an integral ideal $\mm$ prime to $R$. There are
constants $\vartheta>0$ and $C$ such that for $\qq\nmid\mm$
\[
  \sum_{\substack{\Nn\le Yq^2\\(\n,R\qq)=1}}
         |\lambda_\pi(\n) E^\mm_q(\n)|
              \ll (1+Y)^C(\log q)^{-\vartheta}
                   \qquad(Y\ge1).
\]
\end{prop}

For $\mm=(1)$ this bounds the error in \eqref{acttr}
itself. Throughout this section $\mm$ is fixed and all
constants may depend on it.

Fix a list in Proposition~\ref{actual}, formed with
$Y\Nm\mm$ in place of $Y$. Write
\[
 f(t)=t^2+\beta\varpi^2,\qquad
 \rho(\aaI)=\#\{t\bmod\aaI:f(t)\equiv0\bmod\aaI\}.
\]
The root count is multiplicative. At $v\nmid 2\beta\qq$
we have $\rho(v^a)=1+\chi_\beta(v)$ for $a\ge1$,
where $\chi_\beta$ corresponds to
$K=F(\sqrt{-\beta})$. In general
\begin{equation}\label{roots}
          \rho(v)\le2,\qquad
          \rho(v^a)\ll_F Q_v^{\lfloor a/2\rfloor}.
\end{equation}
Indeed when the constant term vanishes modulo $v^a$ count
the multiples of $v^{\lceil a/2\rceil}$. Otherwise a root
has valuation $b<a/2$, and division by a uniformizer to
power $2b$ gives a unit square equation modulo $v^{a-2b}$
with $Q_v^b$ lifts. The number of unit roots is bounded
also at dyadic places by factoring the difference of two
squares.

\subsection{The prime estimate}

\begin{lem}\label{saving}
Exclude $R$ and the prime divisors of $2\beta\qq\frb\mm$ in
the sums below, writing a prime on the summation sign.
For some $c>0$ independent of the list,
\[
 \sideset{}{'}\sum_{Q_v\le z}
   \frac{\rho(v)(|\lambda_\pi(v)|-1)}{Q_v}
                    \le -c\log\log z+C\log(2Y)\qquad(z\ge3).
\]
\end{lem}
\begin{proof}
For $0\le j\le2$ we have
\begin{equation}\label{moments}
 \sideset{}{'}\sum_{Q_v\le z}\frac{\rho(v)a_j(v)^2}{Q_v}
             =\log\log z+O(\log(2Y)).
\end{equation}
Indeed put $\sigma=1+1/\log z$ and recall that
$\rho(v)=1+\chi_\beta(v)$ at the retained places. The sum
is the sum of the two logarithms in Lemma~\ref{edge} for
$\chi=\chi_\beta$, up to $O(\log(2Y))$. The character is
totally odd since $\beta$ is totally positive. Its conductor
divides $(4\beta)$ by the discriminant of the quadratic
order, and $\Nm(\beta)\ll Y$. The omitted primes have
total reciprocal norms $O(\log(2Y))$ since $\qq$ is a
single prime and $\mm$ is fixed. Prime powers of exponent at least two
cost $O(1)$ by temperedness. Finally replacing
$Q_v^{-\sigma}$ by $\us_{Q_v\le z}/Q_v$ costs $O(1)$
by partial summation and the prime ideal bound, since all
traces are bounded.

For $|t|\le2$ the elementary inequality
\[
  2(|t|-1)=t^2-1-(|t|-1)^2
           \le t^2-1-\tfrac19(t^2-1)^2
\]
gives the saving directly. Put $t=\lambda_\pi(v)$.
In \eqref{moments} the terms for $j=1$ and $j=0$ cancel
to leading order, and $j=2$ gives the negative term.
Thus one may take $c=1/18$.
\end{proof}

\subsection{A divisor argument}

\emph{Residue classes.}
Let $\mathbb E$ denote the sum with mass $1/q$ on the
box $t\in\OO_F$ in Proposition~\ref{actual}, using a fixed
upper bound of the form $C_2 Y^{1/(2d)}q^{1/d}$ on each
coordinate. For $1\le Y\le q$ one has
$0<|\Nm_{F/\Q} f(t)|\le q^{C_1}$ for fixed $C_1$ and
large $q$. Fix $0<\delta<1/(4d)$. Uniformly for
$\Na\le q^{2\delta}$,
\begin{equation}\label{box}
  \mathbb E\,\us_{\aaI\mid(f(t))}
       =V_Y\,\frac{\rho(\aaI)}{\Na}\,(1+O(q^{-1/(2d)})),
                  \qquad V_Y\ll(1+Y)^C .
\end{equation}
Here $V_Y$ is the volume divided by $q$ and the covolume
of $\OO_F$. The lattice $\aaI$ contains $(\Na)\OO_F$,
so in each residue class tiles of diameter $O_F(\Na)$
suffice to count the points, by first counting modulo
$(\Na)\OO_F$. Only the boundary layer introduces an error.

\emph{A crude moment.}
We shall use the following rough bound, for each fixed $B>0$,
\begin{equation}\label{moment}
       \mathbb E\,d_F((f(t)))^B\ll_B (1+Y)^{C_B}
                                                    (\log q)^{C_B}.
\end{equation}
Indeed the primes of norm $>q^\delta$ have bounded total
multiplicity. Partition the remaining prime factors, with
repetition, into a bounded number of products of norm at
most $q^\delta$. Start a new product as soon as the next
factor would cross the bound. Two consecutive products
have combined norm greater than $q^\delta$, so the number
is bounded in terms of $C_1,\delta$. By submultiplicativity
and using the largest divisor count among these products,
\[
 d_F((f(t)))^B\ll_B
 \sum_{\substack{\aaI\mid(f(t))\\\Na\le q^\delta}}
                                     d_F(\aaI)^{C_B}.
\]
Apply \eqref{box} and bound the sum by the Euler product
over primes up to $q^\delta$. By \eqref{roots} every
factor is $1+O_B(Q_v^{-1})$. This proves \eqref{moment}.

\emph{The majorant.}
Define a nonnegative multiplicative function $g$ on ideals.
At the primes included in Lemma~\ref{saving} put
$g(v)=|\lambda_\pi(v)|$ and at excluded primes put
$g(v)=2$. For all $a\ge2$ put $g(v^a)=a+1$. Then
\begin{equation}\label{majorant}
   |\lambda_\pi(\n)|\le d_F(\mm)\,g((f(t)))
      \qquad\text{if }(f(t))=\frb\,\mm\n\mathfrak d^{-2},\quad
           \mathfrak d\mid(\mm,\n),\quad(\n,R\qq)=1 .
\end{equation}
This choice of the higher powers includes the cost of
repeated prime factors, even at primes dividing $\frb$.
At a prime $v\mid\mm$, which is excluded, we used
$\ord_v\n\le\ord_v(\mm\n\mathfrak d^{-2})+\ord_v\mm$ and the
inequality $a+b+1\le(a+1)(b+1)$.

\emph{Small primes.}
Set
\[
       L=\log\log q,\qquad M=\frac{L}{\sqrt{\log L}},
       \qquad z=q^{1/M},\qquad \sigma_0=\frac{\log M}{4\log z}.
\]
Take $q$ sufficiently large. Write $a(t)$ for the part of
$(f(t))$ supported on primes of norm at most $z$, including
their full multiplicities. The other prime factors cost
at most $2^{C_1 M}$. Here $M=o(L)$ whereas
$M\log M/L\to\infty$. These two inequalities will allow
us to keep the saving of Lemma~\ref{saving} and to make the
exceptional set smaller than any fixed power of $1/\log q$.

\emph{The exceptional set.}
If $\Nm a(t)>q^\delta$ it has a divisor of norm in
$[q^\delta,q^{2\delta}]$, by multiplying the small factors
successively. Expand the $\sigma_0$-th power of the norm
of this divisor as a positive divisor sum, with local
coefficients $Q_v^{j\sigma_0}-Q_v^{(j-1)\sigma_0}$ for
$j\ge1$. Extending to all small-prime divisors of norm
at most $q^{2\delta}$ and using \eqref{box} gives
\begin{align*}
 q^{\delta\sigma_0}\mathbb E\,\us_{\Nm a(t)>q^\delta}
 &\ll (1+Y)^C
 \prod_{Q_v\le z}\left(1+\sum_{j\ge1}
 \frac{(Q_v^{j\sigma_0}-Q_v^{(j-1)\sigma_0})\rho(v^j)}{Q_v^j}\right)\\
 &\le (1+Y)^C\exp\big(O(\sqrt M\log M)\big)
\end{align*}
up to a fixed factor. For the last bound, \eqref{roots}
and the two geometric series of odd and even indices
bound the inner sum by
$O(\sigma_0(\log Q_v) Q_v^{-1+2\sigma_0})$.
Use $z^{2\sigma_0}=\sqrt M$ and
$\sum_{Q_v\le z}(\log Q_v)/Q_v\ll_F\log z$.
Since $\delta\sigma_0\log q=(\delta/4)M\log M$,
\begin{equation}\label{tiny}
  \mathbb E\,\us_{\Nm a(t)>q^\delta}
                     \ll_A (1+Y)^C(\log q)^{-A}
                                  \quad\text{for every }A>0 .
\end{equation}

\emph{The mean of the majorant.}
Write $g=1*h$ in divisor convolution, so
$h(v^j)=g(v^j)-g(v^{j-1})$. We may replace
$g(a(t))$ in its mean by
$\sum_{\aaI\mid a(t),\ \Na\le q^\delta}h(\aaI)$
with error $O_A((1+Y)^C(\log q)^{-A})$.
Indeed the expressions agree except on \eqref{tiny}
and both are bounded in absolute value by a fixed power
of $d_F((f(t)))$. Apply Cauchy--Schwarz and \eqref{moment}.
Here and below we use any one sufficiently large fixed $A$.
By \eqref{box} the resulting mean equals
\[
 V_Y\sum_{\substack{\Na\le q^\delta\\v\mid\aaI\Rightarrow Q_v\le z}}
              \frac{h(\aaI)\rho(\aaI)}{\Na}
             +O\big((1+Y)^C q^{-1/(2d)}(\log q)^C\big),
\]
using \eqref{roots} for the absolute sum. We may complete
this sum to an Euler product. In fact the tail is at most
\[
 q^{-\delta\sigma_0}\prod_{Q_v\le z}
   \left(1+\sum_{j\ge1}
        \frac{|h(v^j)|\rho(v^j)}{Q_v^{j(1-\sigma_0)}}\right)
 \le \exp\big(-(\delta/4)M\log M+O(L+\sqrt M\log M)\big).
\]
At $\sigma_0=0$ the logarithm of the product is $O(L)$.
The increment has the preceding geometric-series bound,
using $Q_v^{j\sigma_0}-1\le j\sigma_0\log Q_v\,Q_v^{j\sigma_0}$
and $|h(v^j)|\le3$.

\emph{The Euler product.}
The unshifted Euler factors with $h$, including its signs,
are nonnegative. They are the means of $g(v^{\ord_v f(t)})$
over the local integers, by summation by parts. At the
primes of Lemma~\ref{saving} they are
\[
       1+\frac{\rho(v)(|\lambda_\pi(v)|-1)}{Q_v}
                                            +O(Q_v^{-2}).
\]
At the excluded primes they are at most $1+O(Q_v^{-1})$.
It follows from that lemma that their product is
$\ll(1+Y)^C(\log z)^{-c}$. Since $\log\log z=L-\log M$,
the cost $2^{C_1M}$ of the remaining factors is absorbed
by half the saving for large $q$. We have shown
\[
        \mathbb E\, g((f(t)))\ll(1+Y)^C(\log q)^{-\vartheta}
\]
for some $\vartheta>0$. For $Y>q$ the same assertion follows
on increasing $C$, by the elementary divisor bound and
the volume of the box.

\begin{proof}[Proof of Proposition~\ref{error}]
Fix $\mathfrak d\mid\mm$. The ideals
$\mathfrak k=\mm\n\mathfrak d^{-2}$ with $\mathfrak d\mid\n$
are prime to $R\qq$, distinct for distinct $\n$, and of
norm at most $\Nm\mm\,Yq^2$. On the support of $E_q$ one
has $1/\sqrt{\Nm\mathfrak k}\ll 1/q$. By
Proposition~\ref{actual} and \eqref{majorant}, the part of
the sum belonging to $\mathfrak d$ is at most a constant
times the sum of $\mathbb E\,g((f(t)))$ over the lists.
Apply the last estimate, and sum over the polynomially
many lists and over $\mathfrak d$.
\end{proof}
\section{The weighted average}\label{end}

We prove Theorem~\ref{twists}\,(a). Let $\mathcal Q$ be an
infinite set of primes $\qq$ as in
Section~\ref{reduction} such that, for $\qq\in\mathcal Q$,
no product $\Lambda(s,\pi\times\tau)$ with
$\tau\in\cF_\qq$ ramified at $\qq$ has a pole in
$0<\Rea s<1$. Fix an integral ideal $\mm$ prime to $R$.
All limits are taken as $q\to\infty$ with $\qq\in\mathcal Q$,
and we always suppose $\qq\nmid\mm$. Implied constants
may depend on $\mm$.

First we put the whole family at each level into a common
functional equation. We then evaluate a weighted average
of the products at the scale of that equation in two ways.
The functional equation relates its values at
$u/(hq^2)$ and $1/(uhq^2)$, up to a boundary term left by
the members unramified at $\qq$ (Lemma~\ref{fe}). The
trace identities of Section~\ref{definite} give its
asymptotic expansion at both points
(Proposition~\ref{constant}). The comparison of the
constant terms is the relation \eqref{rel}.

\subsection{Local factors}\label{localfactors}

Put
\[
  \Arch(s)=\big((2\pi)^{-2s}\Gamma(s)\Gamma(s+1)\big)^d,
  \qquad H=D_F^4\prod_{v\in R}Q_v^2 .
\]
This is the archimedean factor up to a constant. The
tensor of the two weight-two parameters at each real place
is the sum of the parameter of angular exponent two, the
trivial character and the sign. At the fixed bad places
the finite factor is
\begin{equation}\label{LR}
  L_R(s)=
   \prod_{v\in\ram}\frac{1}{1-Q_v^{-2s}}
       \prod_{v\in S}\frac{1}{(1-Q_v^{-s})(1-Q_v^{-s-1})}.
\end{equation}
At $v\in S$ the tensor is the sum of the special parameters
of dimensions one and three. At $v\in\ram$ the two inertia
invariant lines are exchanged by Frobenius, whose square
on them is one. All these places have conductor exponent two.

The root number is $+1$. The archimedean product at one
place is $i^3 i=1$. At finite places take additive characters
of conductor zero, as the determinant of the tensor is trivial.
At places where $\pi$ is unramified the tensor consists of
two mutually dual twists of $\tau_v$, so the root number
is the determinant of one twist on $-1$, equal to one.
At a Steinberg place the special parameters of dimensions
one and three both have sign one. At a fixed supercuspidal
place, write the common parameter as induction of $\theta$
from the unramified quadratic extension. The character is
trivial on base units and has value $-1$ on a common
uniformizer. The tensor is a sum of the inductions of
$1$ and $\theta^2$. The induction constant is one for
this additive character. The normalized Gauss sum of
$\theta^2$ is $\theta^{-2}(a)=1$, where $a$ lifts a
nonzero trace-zero residue. Indeed, summing over lines
over the residue field of the base gives inner sum
$Q_v-1$ on this line and $-1$ on the others, and $a^2$
reduces to a base unit.

At $\qq$, $\pi$ is unramified. Put $x=q^{-s}$ and write
the product factor as $1/P(x)$ with $P(0)=1$. All local
representations with $\Kq$-invariants have tame parameters,
by the depth-zero classification \cite{BH}. There are three
cases.
\begin{itemize}
\item For $\tau_\qq$ with nontrivial inertial type,
the tensor has no inertia invariants, since the determinant
of $\tau_\qq$ is trivial. The conductor exponent is four
and $P=1$.
\item For an unramified twist of Steinberg, the exponent
is two and $P=1-tx+q^{-1}x^2$. In fact the two reciprocal
roots are the two unitary roots of $\pi_\qq$ multiplied
by the sign of the twist and $q^{-1/2}$.
\item For $\tau_\qq$ good the exponent is zero and
$P=1-tx+ax^2+O(x^3)$ has degree four.
\end{itemize}
Write $j=\deg P$. The conductor including the discriminant
is $Hq^{4-j}$. Choose
\[
 U_\tau(x)=
 \begin{cases}
  1&j=0,\\
  1-tx+qx^2&j=2,\\
  1-tx+ax^2-qtx^3+q^2x^4&j=4 .
 \end{cases}
\]
The identity $U_\tau(x)=q^{j/2}x^j U_\tau(1/(qx))$
puts every product multiplied by $U_\tau(q^{-s})$ into
the functional equation with conductor $Hq^4$. At the
same time
\begin{equation}\label{Uexp}
  \frac{U_\tau(x)}{P(x)}
    =1+\us_{j=2}(q-q^{-1})x^2+\sum_{m\ge3}d_m(\tau)x^m,
  \qquad |d_m(\tau)|\ll q^2(m+1)^3 .
\end{equation}
The bound follows by expanding the reciprocal of a
polynomial of degree at most four with reciprocal roots
of modulus at most one. The absence of a linear term is
the reason for matching the coefficient $-t$.

\subsection{The functional equation and its boundary term}

For $\tau\in\cF_\qq$ put
\[
 \Lambda_\tau(s)=\Arch(s)\,U_\tau(q^{-s})\,L(s,\pi\times\tau),
 \qquad
 \theta_\tau(y)=\frac1{2\pi i}\int_{(2)}\Lambda_\tau(s)\,y^{-s}\,ds .
\]
Here $(c)$ denotes the line $\Rea s=c$ oriented upwards.
By the preceding subsection,
\begin{equation}\label{common}
    \Lambda_\tau(s)=(Hq^4)^{1/2-s}\,\Lambda_\tau(1-s)
\end{equation}
for every member of the family. The sum to which we apply
the functional equation is
\[
 \Theta^\mm_q(y)=\sum_{\tau\in\cF_\qq}
      \nep(\tau)\,\lambda_\tau(\mm)\,\theta_\tau(y).
\]
Put
\[
      h=\sqrt H,\qquad \varkappa=\frac{h\,\Arch(1)}{V}>0 .
\]
We begin with the members unramified at $\qq$. For these
the product with $\pi$ does not depend on $\qq$.

\begin{lem}\label{unram}
Let $\tau\in\cF^0$ and
\[
  \theta^0_\tau(y)=\frac1{2\pi i}\int_{(2)}
            \Arch(s)\,L(s,\pi\times\tau)\,y^{-s}\,ds .
\]
Then $y\,\theta^0_\tau(y)$ is bounded on $y>0$ and tends to
$\Arch(1)\varrho_\tau$ as $y\downarrow0$.
\end{lem}
\begin{proof}
For $y\ge1$ the integral is $O(y^{-2})$. Let $y<1$ and put
\[
  M(s)=\Arch(s)\,L(s,\pi\times\tau)
        -\Arch(1)\varrho_\tau\,\frac{e^{(s-1)^2}}{s-1}.
\]
By Lemma~\ref{mixed} this function is holomorphic on
$\Rea s\ge1$. By part (c) of that lemma and Stirling's
formula it decays rapidly on $1\le\Rea s\le2$, and
$M(1+it)$ is integrable. The subtracted term has inverse
Mellin transform $\Arch(1)\varrho_\tau\,y^{-1}(1+O(y))$,
by moving its contour to $\Rea s=0$ across the pole at
$s=1$. For $M$ move the contour to $\Rea s=1$. The integral
is $y^{-1}$ times a Fourier transform of $M(1+it)$
evaluated at $\log y$. It is $O(y^{-1})$, and $o(y^{-1})$
as $y\downarrow0$ by the Riemann--Lebesgue lemma.
\end{proof}

\begin{lem}\label{fe}
For each fixed $u>0$,
\begin{equation}\label{eqtheta}
 \Theta^\mm_q\left(\frac{u}{hq^2}\right)
   -\frac1u\,\Theta^\mm_q\left(\frac{1}{uhq^2}\right)
   =\varkappa\Big(\frac1u-1\Big)
       \sum_{\tau\in\cF^0}\varrho_\tau\,\lambda_\tau(\mm)+o(1).
\end{equation}
\end{lem}
\begin{proof}
First let $\tau$ be ramified at $\qq$. By
Lemma~\ref{mixed}\,(b) the function $\Lambda_\tau$ has no
pole on $\Rea s\ge1$, hence none on $\Rea s\le0$ by
\eqref{common}, and none in the open strip by the choice
of $\mathcal Q$. Move the contour to $\Rea s=-1$, apply
\eqref{common} and change $s$ to $1-s$. This gives
\[
  \theta_\tau(y)=\frac1{hq^2y}\,
        \theta_\tau\Big(\frac1{Hq^4y}\Big),
  \qquad\text{hence}\qquad
  \theta_\tau\Big(\frac{u}{hq^2}\Big)
     =\frac1u\,\theta_\tau\Big(\frac1{uhq^2}\Big).
\]
For each fixed $q$ rapid decay on the intervening
strip follows from Stirling's formula on the right, the
functional equation on the left, and finite order by
Phragm\'en--Lindel\"of. These members contribute nothing to
\eqref{eqtheta}.

Now let $\tau\in\cF^0$. Then $m(\tau)=q+1$ by the unramified
principal series model, so $\nep(\tau)=1/(Vq(q-1))$. Write
$U_\tau(x)=\sum_{k=0}^4u_kx^k$. Since the reciprocal roots
of $P$ have modulus one, $|t|\le4$ and $|a|\le6$. Thus
$u_0=1$ and $|u_k|\le6q^{k-1}$ for $k\ge1$. Moreover
\[
   \theta_\tau(y)=\sum_{k=0}^4u_k\,\theta^0_\tau(q^ky).
\]
By Lemma~\ref{unram} the terms with $k\ge1$ are
$O(q^{-1}y^{-1})$ uniformly in $y>0$, and
$y\,\theta^0_\tau(y)\to\Arch(1)\varrho_\tau$ as
$y\downarrow0$. At the two arguments $y=u/(hq^2)$ and
$y=1/(uhq^2)$ we obtain
\[
  \nep(\tau)\,\theta_\tau\Big(\frac{u}{hq^2}\Big)
        =\frac{\varkappa\,\varrho_\tau}{u}+o(1),
  \qquad
  \nep(\tau)\,\theta_\tau\Big(\frac1{uhq^2}\Big)
        =\varkappa\,\varrho_\tau\,u+o(1).
\]
Multiply by $\lambda_\tau(\mm)$ and sum over the fixed
finite set $\cF^0$.
\end{proof}

The members of $\cF^0$ have total weight of order $q^{-2}$.
They nevertheless contribute to \eqref{eqtheta}, because
the polar term of $\theta_\tau$ has order $q^2$ at the
scale of the functional equation.

\subsection{The geometric evaluation}

At the good places the geometric series identity is
\[
  \prod_{v\notin R\cup\{\qq\}} L_v(s,\pi\times\tau)
    =\zeta_F^{R\cup\{\qq\}}(2s)
       \sum_{(\n,R\qq)=1}
             \frac{\lambda_\pi(\n)\lambda_\tau(\n)}
                  {(\Nn)^s}.
\]
Define
\[
 \Phi(t)=\frac{1}{2\pi i}\int_{(2)}
        \Arch(s)L_R(s)\zeta_F^R(2s)t^{-s}\,ds,\qquad
 \Phi_q(t)=\Phi(t)-\Phi(q^2t).
\]
For every fixed $A>1$, both kernels are $O_A(t^{-A})$
uniformly in $q$, by integration on the line $A$.

\begin{lem}\label{mainestimate}
For each fixed $u>0$ and $y=u/(hq^2)$,
\[
 \Theta^\mm_q(y)=\sum_{(\n,R)=1}
        b_\mm(\n)\lambda_\pi(\n)\Phi(y\Nn)+o(1).
\]
\end{lem}
\begin{proof}
On $\Rea s=2$ expand the Euler product by the geometric
series identity and \eqref{Uexp}, using
$\zeta_F^{R\cup\{\qq\}}(2s)=(1-q^{-2s})\zeta_F^R(2s)$.
For every $\tau\in\cF_\qq$ this gives
\begin{multline}\label{expand}
 \theta_\tau(y)=\sum_{(\n,R\qq)=1}
   \lambda_\pi(\n)\lambda_\tau(\n)
   \Big(\Phi_q(y\Nn)+\us_{j=2}(q-q^{-1})\Phi_q(q^2y\Nn)\\
     +\sum_{m\ge3}d_m(\tau)\Phi_q(q^my\Nn)\Big).
\end{multline}
Multiply by $\nep(\tau)\lambda_\tau(\mm)$ and sum over
$\tau$. We treat the three terms in turn.

\smallskip
\emph{The first term.}
By \eqref{wtr} it gives
\[
   \sum_{(\n,R\qq)=1}
     \lambda_\pi(\n)\big(b_\mm(\n)+E^\mm_q(\n)\big)\Phi_q(y\Nn)
       =\sum_{(\n,R\qq)=1}
            b_\mm(\n)\lambda_\pi(\n)\Phi_q(y\Nn)+o(1).
\]
Indeed $E^\mm_q$ vanishes below a fixed positive multiple of
$q^2$. Above this cutoff use Proposition~\ref{error} on
dyadic intervals in $\Nn/q^2$. Its polynomial majorant
is summable after the kernel bound with $A$ sufficiently
large.

\smallskip
\emph{The terms of degree $m\ge3$.}
They are $o(1)$ in total. In fact
$|\lambda_\tau(\mm)|\le d_F(\mm)$, and their absolute sum
is bounded for any $A>3$ by
\[
 \ll_{u,A} q^2\sum_{m\ge3}(m+1)^3q^{-(m-2)A}
           \sum_{\n}d_F(\n)^2(\Nn)^{-A}.
\]

\smallskip
\emph{The term of degree two.}
Its coefficient is supported on exactly the representations
in \eqref{wspecial}. Thus for each fixed $\n$,
\[
  (q-q^{-1})\sum_{\tau:\,j=2}\nep(\tau)
        \lambda_\tau(\mm)\lambda_\tau(\n)
               = b_\mm(\n)+O_{\n}(q^{-1}).
\]
At $\mm=\n=(1)$ the same formula bounds the mass of these
representations by $O(1/q)$, so the left side is
$O(d_F(\n))$ uniformly. As $q^2y=u/h$ is fixed, dominated
convergence shows that the degree-two term contributes
\[
         \sum_{(\n,R\qq)=1}
                  b_\mm(\n)\lambda_\pi(\n)\Phi(q^2y\Nn)+o(1).
\]
It restores precisely the term subtracted in
$\Phi_q(y\Nn)$.

\smallskip
\emph{The ideals divisible by $\qq$.}
We have shown that $\Theta^\mm_q(y)$ is the sum of
$b_\mm(\n)\lambda_\pi(\n)\Phi(y\Nn)$ over the ideals prime
to $R\qq$, up to $o(1)$. If $b_\mm(\n)\ne0$ then $\mm\n$ is
a square, so the omitted ideals with nonzero term are of
the form $\qq^2\n'$. Moreover
$|b_\mm(\n)|\le d_F(\mm)(\Nm\mm/\Nn)^{1/2}$. Their total
contribution is therefore $O_u(q^{-1})$ by the kernel
bound and $d_F(\qq^2\n')\le3d_F(\n')$. This proves the
lemma.
\end{proof}

\subsection{The constant term}

The Dirichlet series of the sum in
Lemma~\ref{mainestimate} is an Euler product, since
$b_\mm(\n)$ is the product over $v$ of the local terms
$b_{v^k}(v^j)$ with $k=\ord_v\mm$ and $j=\ord_v\n$. We
first study its factors at the places dividing $\mm$. For a
finite place $v\notin R$ write $Q=Q_v$ and, for $k\ge0$,
\[
  Z_{v,k}(w)=\sum_{j\ge0}\lambda_\pi(v^j)\,b_{v^k}(v^j)\,w^j .
\]

\begin{lem}\label{local}
The series $Z_{v,k}$ converges absolutely for $|w|<\sqrt Q$.
The quotient $Z_{v,k}(Q^{-s})/Z_{v,0}(Q^{-s})$ is holomorphic
and bounded on $\Rea s\ge-1/4$, and
\[
      Z_{v,k}(1)=\lambda_\pi(v^k)\,Z_{v,0}(1).
\]
\end{lem}
\begin{proof}
Let $X_n$ be the polynomial with
$X_n(\alpha+\alpha^{-1})=\sum_{b=0}^n\alpha^{n-2b}$, so that
$\lambda_\pi(v^n)=X_n(\lambda_\pi(v))$. Let $\ell$ be the
linear form on $\C[x]$ with $\ell(X_n)=b(v^n)$. Since
$X_kX_j=\sum_{l=0}^{\min(k,j)}X_{k+j-2l}$ we have
$b_{v^k}(v^j)=\ell(X_kX_j)$. For $j\ge k$ this equals
\[
   \us_{j\equiv k\,(2)}\,Q^{-(j-k)/2}\sum_{i=0}^kQ^{-i},
\]
which gives the convergence. Let $\alpha,\alpha^{-1}$ be
the unitary roots at $v$. The series
$\sum_{i\ge0}\lambda_\pi(v^{k+2i})z^i$ is a polynomial
divided by $(1-\alpha^2z)(1-\alpha^{-2}z)$. By the
displayed formula,
$Z_{v,k}(w)(1-\alpha^2w^2/Q)(1-\alpha^{-2}w^2/Q)$ is
therefore a polynomial in $w$. As
\begin{equation}\label{Zzero}
  Z_{v,0}(w)=\frac{1+w^2/Q}
          {(1-\alpha^2w^2/Q)(1-\alpha^{-2}w^2/Q)},
\end{equation}
the quotient is a polynomial divided by $1+w^2/Q$, and
$|w^2/Q|\le Q^{-1/2}$ on the stated half-plane.

Put $\lambda_j=\lambda_\pi(v^j)$ and
$\lambda_{-1}=0$, $X_{-1}=0$, $Z_{v,-1}=0$. From
$xX_k=X_{k+1}+X_{k-1}$ and the same identity for $X_j$,
\[
 Z_{v,k+1}(1)+Z_{v,k-1}(1)
   =\sum_{j\ge0}\lambda_j\,\ell(xX_kX_j)
   =\sum_{i\ge0}(\lambda_{i+1}+\lambda_{i-1})\,\ell(X_kX_i)
   =\lambda_1Z_{v,k}(1).
\]
The middle step is a rearrangement of an absolutely
convergent series, and the last uses
$\lambda_1\lambda_i=\lambda_{i+1}+\lambda_{i-1}$. This is
the recursion of the $X_k$, so
$Z_{v,k}(1)=X_k(\lambda_1)Z_{v,0}(1)$.
\end{proof}

Put
\[
 \gamma_\mm(s)=\prod_{v^k\Vert\mm}
      \frac{Z_{v,k}(Q_v^{-s})}{Z_{v,0}(Q_v^{-s})} .
\]
By Lemma~\ref{local} this function is holomorphic and
bounded on $\Rea s\ge-1/4$, and
\begin{equation}\label{gammazero}
      \gamma_\mm(0)=\lambda_\pi(\mm).
\end{equation}
By \eqref{Zzero} with $w=Q_v^{-s}$ the factor
$Z_{v,0}(Q_v^{-s})$ is the Euler factor at $v$ of
$L^R(2s+1,\Ad\pi)/\zeta_F^R(4s+2)$. Let
\begin{align*}
 J(s)&=\Arch(s)L_R(s)\zeta_F^R(2s)
       \frac{L^R(2s+1,\Ad\pi)}{\zeta_F^R(4s+2)}\\
 &=\Arch(s)\zeta_F(2s)
       \frac{L^R(2s+1,\Ad\pi)}{\zeta_F^R(4s+2)}
                \prod_{v\in S}\frac{1+Q_v^{-s}}{1-Q_v^{-s-1}} .
\end{align*}
In particular the supercuspidal factors in \eqref{LR}
restore exactly the missing factors of $\zeta_F(2s)$.
The denominator has an absolutely convergent Euler product
and inverse for $\Rea s\ge0$. By Lemma~\ref{edge} the
numerator of the quotient is holomorphic and nonzero there.
The only poles of $J$ on $0\le\Rea s\le2$ are simple poles
at $1/2$ and $0$, of residues $C_{1/2}$ and $C_0$. Indeed
$\zeta_F(2s)$ vanishes to order $d-1$ at zero, whereas
$\Arch(s)$ has a pole of order $d$. All remaining factors
are finite and nonzero there. In particular
\[
              C_0\ne0 .
\]
The two residues do not depend on $\mm$ or on $\qq$.

\begin{prop}\label{constant}
For each fixed $u>0$,
\[
       \Theta^\mm_q\left(\frac{u}{hq^2}\right)
          =C_{1/2}\,\gamma_\mm(\tfrac12)\sqrt{h}\,q\,u^{-1/2}
              +C_0\,\lambda_\pi(\mm)+o(1).
\]
\end{prop}
\begin{proof}
By Lemma~\ref{mainestimate} it suffices to evaluate the sum
there. Its Mellin transform is
\[
 \Arch(s)L_R(s)\zeta_F^R(2s)\prod_{v\notin R}
       Z_{v,\ord_v\mm}(Q_v^{-s})=\gamma_\mm(s)\,J(s).
\]
To use only the closed half-plane, subtract
$C_0\gamma_\mm(0)/(s(s+1))$ from $\gamma_\mm(s)J(s)$. The
inverse Mellin transform of this term is
$C_0\gamma_\mm(0)(1-y)$ for $0<y<1$. Move the remaining
contour to $\Rea s=0$, crossing the pole at $1/2$. By
Lemma~\ref{edge} and Stirling's formula the subtracted
integrand on the new line is integrable. Its inverse
Mellin integral tends to zero as $y\downarrow0$ by
the Riemann--Lebesgue lemma. Thus the sum in
Lemma~\ref{mainestimate} equals
\[
   C_{1/2}\,\gamma_\mm(\tfrac12)\,y^{-1/2}
          +C_0\,\gamma_\mm(0)+o(1)\qquad(y\downarrow0).
\]
Put $y=u/(hq^2)$ and use \eqref{gammazero}.
\end{proof}

The identity \eqref{gammazero} is the reason for the
appearance of $\lambda_\pi(\mm)$. The local terms $b(v^n)$
are the moments $\int X_n\,d\mu_v$ of the spherical
Plancherel measure at $v$. Accordingly $Z_{v,k}(1)$ is the
value at the parameter of $\pi_v$ of $X_k$ times the density
of $\mu_v$ with respect to the Sato--Tate measure.

\subsection{Proof of Theorem~\ref{twists}}

Insert Proposition~\ref{constant} at $u$ and at $1/u$ into
\eqref{eqtheta}. The terms of order $q$ agree, and the
constants give
\[
  C_0\,\lambda_\pi(\mm)\Big(1-\frac1u\Big)
     =\varkappa\Big(\frac1u-1\Big)
        \sum_{\tau\in\cF^0}\varrho_\tau\,\lambda_\tau(\mm)+o(1).
\]
Apart from the error term nothing here depends on $q$.
Take $u=2$ and let $q\to\infty$ in $\mathcal Q$. We obtain
\[
   C_0\,\lambda_\pi(\mm)
     =-\varkappa\sum_{\tau\in\cF^0}\varrho_\tau\,\lambda_\tau(\mm),
\]
which is \eqref{rel}. This proves part (a) of
Theorem~\ref{twists}. Part (b) was deduced from it in
Section~\ref{reduction}. \qed

\begin{rem}\label{mass}
For $\mm=(1)$ the relation reads
$\sum_{\tau\in\cF^0}\varrho_\tau=-C_0/\varkappa$. In
particular $\cF^0$ is not empty, and some product
$L(s,\pi\times\tau)$ with $\tau\in\cF^0$ has a pole at
$s=1$.

The constants can be tested when $\pi$ is itself a member
$\tau_0$ of $\cF^0$, where the relation must hold with
$c_{\tau_0}=1$. In that case
$L(s,\pi\times\tau_0)=L_R(s)\zeta_F^R(s)L^R(s,\Ad\pi)$.
The class number formula at $s=1$ and at $s=0$, with the
functional equation of $\zeta_F$, gives
\[
  -\frac{\varkappa\,\varrho_{\tau_0}}{C_0}
     =\frac{2^{1-d}\,|\zeta_F(-1)|}{2^{|S|}\,V}
               \prod_{v\in R}(Q_v-1).
\]
This is one by the mass formula for the quaternion algebra
of Section~\ref{definite}. We do not use this check.
\end{rem}

\raggedbottom
\section{From residual representations to weight two}\label{res}

Let $K$, $p$ and $\rb$ be as in Theorem~\ref{serre}.
For $p=2$ we first twist to make the determinant trivial.
Indeed $\det\rb$ has odd order, so its inverse has a
square root in the group it generates. A Teichm\"uller
lift undoes this twist on the automorphic side.
For nonsoluble image we will construct one lift satisfying
all three hypotheses of Theorem~\ref{detector}.

\subsection{Soluble image}

First suppose that the image is soluble. For odd $p$
the Fong--Swan theorem gives an irreducible Artin lift.
Each complex conjugation still has eigenvalues $1,-1$.
Automorphic induction \cite{AC} in the dihedral case and
Langlands--Tunnell \cite{Tun} in the tetrahedral and
octahedral cases give a cuspidal Hilbert form of parallel
weight one. Compare \cite[proofs of Theorems~2.5 and 4.1]{AKT}.

For $p=2$ we use an elementary observation that also
applies to the local problem below. Any finite soluble
irreducible subgroup of $\SL_2(\bF_2)$ preserves an
unordered pair of distinct lines. Indeed a minimal
nontrivial normal subgroup is elementary abelian. It has
odd order, since a normal two-subgroup would have a
nonzero invariant space stable under the whole group.
The only scalar in $\SL_2(\bF_2)$ is the identity. Thus
the abelian subgroup has two distinct common eigenlines,
permuted transitively by irreducibility.

Consequently $\rb$ is induced from a character of a
quadratic extension. Lift this character by Teichm\"uller
and twist it by a quadratic character so that the signs
at the two places above each split real place are opposite.
Such a twist exists by weak approximation and has trivial
reduction. At a nonsplit real place conjugation exchanges
the two lines. The induction is therefore totally odd and
remains irreducible by reduction. Cyclic automorphic
induction \cite{AC} again gives a cuspidal form of weight one.

We explain the passage to regular weight, also when $p$
ramifies in $K$. Write $f$ for the normalized weight-one
newform, of character $\chi$. Its ideal coefficients are
integral by the Artin series and its first coefficient is one.
Choose a sufficiently large even $k$ divisible by $p-1$.
By \cite[Theorem~8.10]{Sil} there is a form of level one,
weight $k$ and trivial character with expansion congruent
to one at every cusp. In the unitary convention take the
corresponding form multiplied by $(\Nm\disc_K)^{-k/2}$,
where $\disc_K$ is the different, as in
\cite[Proposition~4.21(1)]{Sil}. On the component indexed
by an ideal $\mathfrak t$ the normalizing factor in weight
$j$ is $(\Nm\mathfrak t)^{-j/2}$. These factors multiply
when weights add, so the product has the same normalized
expansions as $f$ modulo $p$ on every component. In the
formula for $T_v$ at a good place $v\nmid p$, the factor
in the second term changes from $\chi(v)$ to $\chi(v)Q_v^k$,
which has the same reduction \cite[(90)--(91), (97)]{DK}.
Thus the product gives a nonzero residual eigenvector in
the lattice of weight-$k+1$ cusp forms with integral
normalized coefficients. The lifting lemma \cite[Lemme~6.11]{DS} gives
a characteristic-zero eigensystem. The same congruence
identifies the determinants at good places, so Chebotarev
and Brauer--Nesbitt identify its reduction with $\rb$.

\subsection{Local lifts in residual characteristic two}

We retain the actual local representation, including its
extension class. We may enlarge finite coefficient fields
throughout. Potentially Barsotti--Tate here means
potentially crystalline with weights $\{-1,0\}$ at every
embedding.

\begin{lem}\label{localtwo}
Let $L$ be a nonarchimedean local field of characteristic
zero. Every continuous $\bar s:G_L\to\SL_2(\bF_2)$ has
a lift of determinant $\eps_2$ which is potentially
Barsotti--Tate if $L$ is dyadic and has finite inertia
otherwise.
\end{lem}
\begin{proof}
\emph{Irreducible case.}
The finite image is soluble by the ramification filtration.
By the observation in the soluble case it permutes two
eigenlines transitively. Thus $\bar s$ is induced from a
character of a quadratic extension $L'/L$.

Away from two lift the inducing character by Teichm\"uller.
At two start with a crystalline character of $G_{L'}$ of
weights $-1,0$ on the two extensions of each embedding of
$L$, obtained as a product of labelled Lubin--Tate
characters. Twist by the Teichm\"uller lift of the quotient
of the desired residue by its reduction. The induction of
the resulting character has the required local properties
apart from its determinant. Indeed over $L'$ it is a sum
of two characters with the indicated weights at two.

Write $\eta$ for $\eps_2$ divided by this determinant. It
reduces to one and has finite inertia, at two because it
is de Rham of weight zero at every embedding. By reciprocity,
extend $\eta$ from $L^\times$ to a character $\eta'$ of
$(L')^\times$ with these same properties. On units take a
finite quotient by a deep enough principal unit subgroup
of $L'$ and extend the given character on the Sylow
two-subgroup, using roots of unity of two-power order.
For uniformizers write $\varpi_L=u\varpi_{L'}^e$. Choose
$\eta'(\varpi_{L'})$ to be an $e$-th root of
$\eta(\varpi_L)/\eta'(u)$. It reduces to one since $e=1$
or $2$. Multiplying the inducing character by $\eta'$
changes the determinant by $\eta$, since transfer corresponds
to the inclusion $L^\times\hookrightarrow (L')^\times$.

\smallskip
\emph{Reducible case away from two.}
Let $\alpha,\alpha^{-1}$ be the characters on a stable line
and its quotient. If $\alpha\ne1$, the extension splits.
Indeed $H^1(L,\bF_2(\alpha^2))=0$ by local duality and
the Euler characteristic formula. Use the lift
$[\alpha]\oplus\eps_2[\alpha]^{-1}$, with brackets denoting
Teichm\"uller lifts. For an unramified representation one
can simply lift Frobenius and adjust its determinant.

It remains to lift a ramified extension of the trivial
character by itself. Its upper entry is additive and hence
factors through the tame quotient. Normalize the basis so
that a generator of the pro-two part of tame inertia has
upper entry one. Let $x$ lift the upper entry of arithmetic
Frobenius and put $q=\#k_L$, where $k_L$ is the residue
field. Use the integral matrices
\[
  T=\begin{pmatrix}1&1\\-2&-1\end{pmatrix},\qquad
  C=\begin{pmatrix}1&0\\-2&-1\end{pmatrix}.
\]
They satisfy $T^2=-I$, $C^2=I$, $CT=-TC$, and $C$ reduces
to $I$. Send the tame generator to $T$ and Frobenius to
\[
   \Phi=C^e(aI+xT),\qquad
   e\in\{0,1\},\quad (-1)^e=(-1)^{(q-1)/2},\qquad
   a^2=(-1)^e q-x^2 .
\]
Then $\Phi T\Phi^{-1}=T^q$ and the determinants are $1,q$.
The integral root $a$ satisfies $\bar a+\bar x=1$ by
squaring, giving the required reduction. These matrices
define a continuous tame lift with inertia of order four.

\smallskip
\emph{Reducible case above two.}
Let $\alpha$ be the character on the residual subline and
$c\in H^1(L,k(\bar\eps_2\alpha^2))$ the extension
class over a finite residue field $k$. We seek a character
$\mu$ lifting $\alpha$, with finite inertia and $\mu^2\ne1$,
such that $c$ lifts to
\[
               H^1(L,T),\qquad T=\OO(\eps_2\mu^2).
\]
Here $\OO$ is the ring of integers of a sufficiently large
coefficient field $E$, with uniformizer $\varpi$ and residue
field $k$. Such a class gives an extension of $\mu^{-1}$
by $\eps_2\mu$. If $\alpha\ne1$, take $\mu=[\alpha]$.
Local duality gives $H^2(L,T)=0$, so reduction on $H^1$
is surjective.

Suppose $\alpha=1$. The idea is to vary the obstruction
line in a plane in $H^1(L,k)$. Let $u$ be the unramified
additive character taking value one on a fixed Frobenius.
Choose a character $\theta$ of order four on inertia,
trivial on this Frobenius, using a free $\Z_2$-factor of
the principal units. The character
\[
             t=(\theta^{-2}-1)/2\bmod\varpi
\]
is additive and ramified. Under the local Tate pairing,
the annihilator of $c$ in the plane spanned by $t,u$ has
dimension at least one. Choose a nonzero vector $bt+au$
in it, scaled so that $b=0$ or $1$. Put $\mu=\theta^b\nu$
where $\nu$ is unramified and
$\nu(\Frob_L)^{-2}=1+2\widetilde a$ for a lift
$\widetilde a$ of $a$. The required square root reduces to
one. For $\rho=\mu^{-2}$ we obtain
\[
  (\rho-1)/2\bmod\varpi=bt+au,\qquad
  \big(\rho(g)-1:g\in G_L\big)=(2)\subset\OO .
\]
In particular $\mu^2\ne1$.

By $\OO$-linear local Tate duality, the boundary
$H^1(L,k(1))\to H^2(L,T)[\varpi]$ is dual to the
connecting map
\[
  H^0(L,(E/\OO)(\rho))/\varpi\longrightarrow H^1(L,k)
\]
for multiplication by $\varpi$. The ideal $(2)$ computed
above shows that the invariants are generated by $1/2$
modulo $\OO$. Lifting this generator to $1/(2\varpi)$
gives boundary $(\rho-1)/2\bmod\varpi$. This pairs to
zero with $c$, so the obstruction vanishes.

Finally set $V=T[1/2]$. We have $H^0(L,V)=H^2(L,V)=0$
by the weights and by $\mu^2\ne1$, respectively. The
Euler characteristic formula and \cite[Corollary~3.8.4]{BK}
give
\[
  \dim_E H^1(L,V)=[L:\Q_2]=\dim_E H^1_f(L,V),
\]
since every weight of $V$ is $-1$. Restriction preserves
the finite subspace by its definition using $B_{\rm cris}$.
Over a field where $\mu$ becomes unramified both characters
are crystalline, hence so is the extension. This proves
potential Barsotti--Tate reduction.
\end{proof}

\subsection{Matching the ordinary places at two}

The lifting theorem we use compares two Barsotti--Tate
representations place by place. We first explain how to
change an ordinary modular lift at any chosen subset of
the dyadic places while preserving the central character.

\begin{prop}\label{matchtwo}
Let $r:G_K\to\GL_2(\bQ_2)$ be continuous and finitely
ramified, with determinant $\eps_2$ and nonsoluble residual
image. Suppose it is potentially Barsotti--Tate at every
place above two and has finite inertia at all other finite
places. Then $r$ is modular over a totally real Galois
extension of $K$.
\end{prop}
\begin{proof}
By \cite[Proposition~6.7]{Th2} there is a totally real
Galois extension $B/K$ disjoint from the residual field
and a parallel weight-two cuspidal Hilbert form $f$ over
$B$, everywhere unramified at finite places, of trivial
central character and ordinary at every dyadic place,
with residual representation $\rb|_{G_B}$. Here we take
the dual of the weight-zero representation in Thorne's
convention. This gives determinant $\eps_2$, and the
residue is self-dual. We may assume $[B:\Q]$ even by
composing with a totally real quadratic extension of $K$
disjoint from the compositum of $B$ and the residual field.
The base change stays cuspidal by residual irreducibility.
Partition the places of $B$ above two into the set $J$
where $r$ is potentially ordinary and its complement $J'$.

Transfer $f$ by Jacquet--Langlands to the totally definite
quaternion algebra over $B$ split at all finite places.
Choose a sufficiently large odd place $a$ outside the
ramification of $r$ with $\rb(\Frob_a)$ having distinct
eigenvalues. Such places exist by Chebotarev since the
residual image contains an element of odd order greater
than one. Use principal congruence level at $a$, maximal
level away from $a$ and $J'$, and at each $v\in J'$ the
pro-two Iwahori
\[
 I_v^+=
 \left\{\begin{pmatrix}a_1&b\\ \varpi_v c&d_1\end{pmatrix}
 \in\GL_2(\OO_{B_v}):\ a_1,d_1\equiv1\bmod\varpi_v\right\}.
\]
Fix a nontrivial additive character
$\psi_v:k_v\to\{\pm1\}$ of the residue field and set
$\eta_v(g)=\psi_v(\bar b+\bar c)$. The two entries used
here add under multiplication modulo $\varpi_v$, so
$\eta_v$ is a character. It is trivial on the centre
and reduces to the trivial character.

Any irreducible smooth characteristic-zero representation
containing $\eta_v$ is supercuspidal. In fact, for the
upper triangular Borel $P$ and the permutation matrix $s$,
Iwasawa and Bruhat decomposition give
$\GL_2(B_v)=PI_v^+\sqcup PsI_v^+$. The diagonal residue
group can be absorbed on the left in both cells. A vector
of character $\eta_v$ in a principal series vanishes at
$1$ and $s$ by testing respectively the upper and lower
unipotents in $I_v^+$. Exactness of taking the
$\eta_v$-part in characteristic zero excludes all
subquotients as well.

At this fixed level compare the two integral spaces of
weight-two quaternionic forms of trivial central character,
using first the trivial level character and then
$\prod_{v\in J'}\eta_v$. Their double coset representatives
are the same. The level at $a$ makes stabilizers modulo
the centre trivial by \cite[(3.1.2)]{Kis}. Evaluation on
the representatives thus identifies both lattices with
direct sums of copies of the coefficient integers.
In the double coset formula for any Hecke operator away
from $a$ and $J'$, the only change is multiplication of
the summands by values of the level character. Consequently
the two reductions are identified as Hecke modules.
This comparison includes the integral spherical operators
$T_v$ for $v\in J$ in weight two.

Scale the transferred form to a primitive eigenvector in
the first lattice. The comparison gives a nonzero eigenvector
modulo the maximal ideal in the second lattice. By
\cite[Lemme~6.11]{DS} its eigenvalues lift to a
characteristic-zero eigensystem. The good traces and
determinants recover $\rb|_{G_B}$ by Chebotarev, which
also excludes norm characters. Transfer back to obtain a
cuspidal Hilbert form $g$. We verify its local properties
using \cite[(1) and Theorem~1]{Ski}.
\begin{itemize}
\item At $v\in J$ the form $g$ is spherical and its $T_v$
eigenvalue $a_v$ is still a unit. On the cohomological
dual, of weights $0,1$, the polynomial of
$\varphi^{[k_v:\F_2]}$ on each residue embedding is
$X^2-a_v X+Q_v$. The unit root defines a slope-zero
line. Its Hodge number is nonnegative by the weights
and at most zero by weak admissibility. The line is
therefore weakly admissible and gives an unramified
subcharacter, hence an ordinary quotient in our convention.
\item At $v\in J'$ the Weil parameter is irreducible with
zero monodromy. Thus the representation is potentially
Barsotti--Tate. After finite Galois extension an ordinary
filtration would have a subline on which inertia acts
by $\eps_2$. Such a line is unique since the quotient is
unramified. It would descend, contradicting irreducibility
of the Weil parameter.
\item At the place $a$, nonzero monodromy would force the Frobenius
eigenvalues to have ratio $Q_a^{\pm1}$. They would coincide
on reduction since $Q_a$ is odd, contrary to the choice
of $a$. Thus the representation has finite inertia there.
\end{itemize}

Choose a soluble totally real Galois extension $C/B$
disjoint from the residual field over $B$ by
\cite[Lemma~A.2.1]{blggt}. Prescribe local extensions
over which $r$ and the representation of $g$ are
Barsotti--Tate above two and unramified at the other
finite places, making the residue trivial at every dyadic
place. Include fields of ordinarity at $J$ and require
all real places to split. Soluble base change of $g$ to
$C$ is cuspidal and spherical at every finite place.
Both determinants equal $\eps_2$. The ordinary places
of both representations are precisely those above~$J$.

Since $[C:\Q]$ is even, transfer the base change to the
totally definite quaternion algebra over $C$ split at
every finite place. Apply \cite[(3.2.8) and Proposition~3.2.9]{Kis}
with $\Sigma=\varnothing$, $\psi=1$ and sufficiently
small auxiliary level at a fresh odd place as above.
The residual image is still nonsoluble, and triviality
of the dyadic restrictions removes any condition on
the residue degrees. This gives modularity of $r|_{G_C}$.
Soluble descent \cite[Lemma~2.2.2]{blggt} gives modularity
over $B$, which is Galois over $K$.
\end{proof}

\subsection{The initial lift}

Suppose now that the image is nonsoluble. Write $\nu$ for
the Teichm\"uller lift of $\det\rb\,\bar\eps_p^{-1}$.
It is totally even and is trivial at $p=2$. The image on
$G_{K(\zeta_p)}$ remains nonsoluble since the quotient is
abelian. Hence this restriction is absolutely irreducible.

\begin{lem}\label{aux}
There is a fresh prime $\la\nmid 2p$ with
$\nu|_{G_{K_\la}}=1$ at which one can prescribe an
irreducible tame induction as in Theorem~\ref{detector},
lifting $\rb$ with determinant $\eps_p$.
\end{lem}
\begin{proof}
For odd $p$ prescribe the conjugacy class of a real
conjugation in the residual field with $\zeta_p$
adjoined. Then $Q_\la\equiv-1\bmod p$ and the residual
Frobenius has eigenvalues $1,-1$. In particular
$\nu$ is trivial there. Put $h=p$.

For $p=2$ the determinant is one. By Dickson's classification
the nonsoluble image in $\SL_2(\bF_2)$ is isomorphic to
$\SL_2(\F_{2^a})$ for some $a\ge2$. It is perfect, so the
residual field is disjoint from $K(i)$ over $K$. Prescribe
a nonidentity involution in the image and $Q_\la\equiv-1\bmod4$.
Put $h=4$. In both cases Chebotarev gives such a place.

Send a generator of tame inertia and an arithmetic
Frobenius to the respective matrices
\[
  \begin{pmatrix}\zeta_h&0\\0&\zeta_h^{-1}\end{pmatrix},
      \qquad
  \begin{pmatrix}0&-Q_\la\\1&0\end{pmatrix}.
\]
These satisfy the tame relation and the determinant
condition. Inertia becomes trivial on reduction. At odd
$p$ the reduced Frobenius has the prescribed eigenvalues.
At two it interchanges the basis vectors, hence is the
required nontrivial unipotent up to conjugacy.
The two distinct inertia characters in characteristic zero
are interchanged by Frobenius. The same holds throughout
the chosen component by constancy of inertial type
\cite[Lemma~1.3.4]{blggt}.
\end{proof}

\begin{prop}\label{initial}
There exists a finitely ramified lift $r$ of $\rb$,
of parallel weight two and determinant $\eps_p\nu$,
modular over a totally real Galois extension of $K$
and with the supercuspidal type of Lemma~\ref{aux}.
\end{prop}
\begin{proof}
Let $\Sigma$ consist of the places above $p$, the ramified
places of $\rb$ and the place $\la$ of Lemma~\ref{aux}.
At $\la$ use the point of that lemma throughout. At every
other place of $\Sigma$ choose a local lift with determinant
$\eps_p\nu$ as follows.

If $p=2$ use Lemma~\ref{localtwo}. For odd $p$ take the
definite local lifts of \cite[Propositions~7.7.1 and
7.8.1]{sno}, of weight two above $p$. In the cyclotomic
extension case of the latter proposition one may choose the
lifted Kummer class to have nonzero valuation by adding a
multiple of the uniformizer class vanishing on reduction.
This ensures definite type $\mathrm C$. As in
\cite[\S7.9]{sno}, the ratio of the desired determinant
to that of each lift is a character of finite $p$-power
order. Twist by its unique square root of $p$-power
order. This preserves the reduction and the definite
type. In the exceptional case of \cite[Definition~4.1.1]{egpz}
apply Lemma~\ref{five} to these local data.

In all other cases we use \cite[Definition~2.1.2 and
Theorem~4.2.1]{egpz}. Work geometrically, enlarging the
coefficient field as needed. Above $p$ fix a finite Galois
extension over which the chosen point is semistable, and
fix its Hodge type. Choose components through our points
in the fixed determinant local lifting rings. At two we
require zero monodromy at every finite place. To see that
this is a component condition, first fix the inertial type.
It is locally constant by the finite descent action above
$p$ and by \cite[Lemma~1.3.4]{blggt} elsewhere. The
zero-monodromy locus is a union of components, including
for scalar type, by \cite[Theorem~3.3.8 and the discussion
preceding it]{BG}. Indeed with fixed determinant its
framed generic fibre has the full dimension, three away
from $p$ and $3+[K_v:\Q_p]$ above $p$. Our points make
these choices nonempty.

The global determinant is totally odd and the residual
cyclotomic restriction is absolutely irreducible. The
prescribed lift theorem now gives a lift on the chosen
components, unramified outside $\Sigma$. At $p=2$ it has
finite inertia away from two and is potentially
Barsotti--Tate above two. Proposition~\ref{matchtwo}
gives its potential modularity.

For odd $p$ use \cite[Theorem~5.1.1]{sno} with the
compositum of the residual and cyclotomic fields in the
avoidance data. Over the resulting totally real Galois
extension the reduction has a weight-two modular witness
and its cyclotomic restriction stays absolutely irreducible.
Apply \cite[Theorem~1.1]{KT} to the dual of the lift,
of weights $0,1$ in the convention of that theorem,
using the dual witness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{serre}]
The soluble case has been proved above. Otherwise the
lift of Proposition~\ref{initial} is absolutely irreducible
by reduction and Theorem~\ref{detector} gives its
modularity over $K$. Reducing, and undoing the possible twist at two
by its finite order lift, proves the assertion.
\end{proof}

\appendix
\section{The exceptional image in characteristic five}\label{appfive}

The prescribed lift theorem excludes one projective image
in characteristic five. We construct the lift and prove
potential modularity together. The key is to impose one
additional local condition over $K$ before looking for a
characteristic-zero point. All places above this prime
will then be available for the theorem of Khare--Thorne
over the field of residual modularity.

\begin{lem}\label{five}
If $p=5$ and the projective kernel field $M/K$ of $\rb$
has group $S_5$ and contains $\zeta_5$, the conclusion
of Proposition~\ref{initial} holds.
\end{lem}
\begin{proof}
The maximal abelian quotient of $S_5$ has order two.
Since $K$ is totally real, $K(\zeta_5)$ is the quadratic
sign field and is totally imaginary. Every nontrivial
Galois subextension of $M/K$ contains this field. Thus
$M$ is disjoint from every totally real Galois extension
of $K$. Passing to normal closures shows that restriction
to any totally real extension preserves the projective
image.

\smallskip
\emph{Local conditions.}
At primes above five and at primes of residual ramification
use the determinant-corrected local lifts in the proof of
Proposition~\ref{initial}. Take the fixed-determinant
framed quotients of \cite[Propositions~7.3.1 and 7.4.1]{sno}
for their definite types and inertial types. Include also
the tame type at $\la$ of Lemma~\ref{aux}. It has definite
type $\mathrm{AB}$ in Snowden's notation, since after
killing inertia its Frobenius roots have equal absolute
value and hence cannot have ratio a residue cardinality.
These choices give nonzero reduced flat local rings over
the coefficient integers $\OO$ of relative dimensions
three away from five and $3+[K_w:\Q_5]$ at $w\mid5$.

Fix finite local Galois extensions killing the inertial
types and the restrictions of $\rb$ and $\nu$.
At five, types $\mathrm A,\mathrm C$ give ordinary
semistable conditions and type $\mathrm B$ gives the
nonordinary Barsotti--Tate condition. Away from five,
type $\mathrm{AB}$ gives the unramified condition and
type $\mathrm C$ gives the Steinberg closure.
In particular $\la$ requires no ramification in the
auxiliary problem.

\smallskip
\emph{A field of residual modularity.}
Use \cite[Theorem~5.1.1]{sno} to obtain a weight-two
residual witness over a totally real Galois extension
$T/K$. Make a soluble totally real Galois extension of
$T$ containing the field of the totally even character $\nu$
and the prescribed extensions locally, by
\cite[Lemma~A.2.1]{blggt} and composition. The witness
base changes cuspidally by residual irreducibility.
In applying Khare--Thorne we use the dual residual
representation and the corresponding weight-two witness.
The prescribed determinant is now $\eps_5^{-1}$.
Use \cite[Lemma~9.2]{KT} after
further soluble extension to obtain an ordinary form
of Iwahori level at the designated ordinary places,
spherical and nonordinary at the other places over five,
Steinberg up to unramified twist at the designated
places away from five and unramified elsewhere.

Make one totally real quadratic extension split at the
controlled places. The resulting field $B$ has even degree
over $K$ and over $\Q$. The set $R$ of Steinberg places
away from five has even cardinality. The residue over $B$
is unramified outside five and trivial above five and
at $R$. At $R$ the norms are one modulo five by the
determinant. The central character of the form is
unramified everywhere at finite places and trivial on
reduction. Twist by its inverse square root of five-power
order to make the character trivial.

\smallskip
\emph{The unipotent prime.}
Let $B^g$ be the normal closure of $B/K$. The linear
image of $G_{B^g}$ maps onto $S_5$, so by Cauchy's
theorem it contains an element of order five. This is a
nontrivial unipotent matrix and its projective image
is even. Apply Chebotarev to a preimage in the compositum
of $B^g$ and the residual field. We obtain a fresh place
$v$ of $K$ split completely in $B^g$ having this residual
Frobenius up to conjugacy. Thus $Q_v\equiv1\bmod5$ by
the sign field and $\nu(v)=1$ by the determinant.

At $v$ impose the condition $D^{\mathrm{St}(\mathrm{uni})}$
of \cite[Proposition~6.6]{KT} in the dual convention.
It prescribes an extension of $\chi\eps_5^{-1}$ by
$\chi$ with $\chi$ unramified, and its framed ring is
formally smooth of relative dimension three. The set $V_2$ of
places of $B$ above $v$ is nonempty and even. Use
$Q_0=V_2$ and $V_1=\varnothing$ in \cite[\S7]{KT}.
Enlarge the coefficient field to contain the residual
eigenvalues and the images of the embeddings at five.

At every place in $V_2$ the two residual eigenvalues are
one, their ratio equals the norm modulo five and Frobenius
has order five. Thus \cite[Lemma~5.2]{KT} gives simultaneous
level raising at $V_2$, with the local conditions at five
retained as in \cite[Lemma~4.13]{Th16} and
\cite[proof of Theorem~9.1]{KT}. More explicitly, the
degeneracy and trace maps and the vanishing cycle sequences
commute with the operators at five. Throughout, localize
at the reductions of the unit $U_w$-eigenvalues at ordinary
places and at $T_w=0$ modulo the maximal ideal at the
nonordinary places. The latter condition makes both roots
nonunits since the constant term also reduces to zero.

At the auxiliary place $a$ of \cite[Lemma~7.1]{KT} keep
the projector from $U_1^1(a)$ to $U_0(a)$ throughout
level raising. This is the average over the diagonal
quotient $(k_a^\times)^2$, of order $(Q_a-1)^2$ prime to
five. The initial spherical vector is fixed by this
projector and all maps at the other places commute with it.
A special representation at $a$ would give residual
squared trace divided by determinant equal to
$(1+Q_a)^2/Q_a$, excluded by the choice of $a$. The
factor at $a$ is therefore spherical. Correct the
unramified central character as above. We have obtained
the weight-two form required in \cite[\S7]{KT}, with
$V_2$ nonempty. This construction uses only the congruence
$Q_v\equiv1\bmod5$ on the norm of the fixed prime.

\smallskip
\emph{Finiteness and existence of a lift.}
By \cite[Theorem~7.2]{KT} the prepared deformation ring
over $B$ surjects with nilpotent kernel onto a finite
algebra over the ordinary Iwasawa algebra. The ring is
Noetherian. Filtering by powers of the kernel shows that
the deformation ring is itself finite over the Iwasawa
algebra. Its specialization $R_B^0$ at the augmentation
is consequently finite over $\OO$.

Let $R_K$ be the global deformation ring with determinant
$\eps_5\nu$ and the local conditions just chosen, including
the one at $v$, unramified elsewhere. Restriction and
duality give a map $R_B^0\to R_K$. To check factorization,
work on the original reduced flat \emph{local} rings,
where it suffices to check characteristic-zero points.
At the ordinary places the restricted dual admits a line
with trivial inertial character. The ordinary quotient
records the existence of the line, so a choice of line
over the original ring is unnecessary. The nonordinary
and Steinberg conditions follow from the prepared types
in the same way \cite[Propositions~5.13--5.15]{Th16}.
At $v$ the local fields are unchanged. This verification
precedes passage to global quotients, where torsion may
occur. The map is finite by \cite[Lemma~6.3.1]{sno},
since the residual restriction is absolutely irreducible.
Hence $R_K$ is finite over $\OO$.

Put $d=[K:\Q]$ and let $m$ count the finite places of the
deformation problem over $K$, including $v$. The completed
local tensor product has dimension $1+d+3m$. The
presentation in \cite[proof of Proposition~6.2.1]{sno}
adds $u+m-1$ variables and imposes at most $u+d$ relations
for some $u\ge0$. The required dual invariant space
vanishes by absolute irreducibility over $K(\zeta_5)$
and Schur's lemma on trace-zero matrices. Removing the
$4m-1$ framing variables gives
\[
  \dim R_K\ \ge\ 1+d+3m+(u+m-1)-(u+d)-(4m-1)=1.
\]
A finite $\OO$-algebra of positive dimension has a
characteristic-zero point. Its lift has the prescribed
supercuspidal type at $\la$.

\smallskip
\emph{Modularity of the restriction.}
The point over $B$ factors through the prepared Hecke
algebra since the kernel is nilpotent. Its character
on the ordinary Iwasawa algebra is the augmentation.
The dual ordinary module at infinite level is finite
over this Iwasawa algebra and faithful over the Hecke
algebra acting on it. Its fibre at the point is nonzero
by Nakayama's lemma. Finite-level control
\cite[Proposition~6.4]{Th16} identifies the specialization
at trivial diamond character with the corresponding part
of the dual space of weight-two forms. Jacquet--Langlands
and the good Frobenius polynomials give modularity over
$B$. Residual irreducibility excludes characters.

Finally $B^g/T$ is soluble. Indeed $B/T$ is obtained by
soluble extensions and $T/K$ is Galois, so the conjugate
normal closures over $T$ are soluble. Thus $B^g/B$ is
soluble as well. Since the residue remains irreducible,
base change to $B^g$ by \cite[Lemma~2.2.2]{blggt} gives
the required Galois field of modularity.
\end{proof}

\subsection*{AI disclosure}
ChatGPT was used to develop the arguments, consult the cited
literature and draft this manuscript.

\end{document}